%% file: main.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\input{macros}
\input{lean-status}

\pdftrailerid{}
\hypersetup{pdftitle={Superposing Latin squares at random},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title{Superposing Latin squares at random}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\subjclass[2020]{Primary 05B15; Secondary 60F05, 60C05}
\keywords{Latin square, orthogonality, $r$-orthogonal Latin squares, conjugates of a Latin square, intercalate, combinatorial central limit theorem}

\begin{abstract}
We superpose two Latin squares of order $n$ and count the different ordered pairs of symbols. If the squares $J$, $K$ are fixed and the rows and columns of one of them are permuted at random, the mean of this number is $n^2(1-D_n/n!)$, where $D_n$ is the number of derangements; this simple remark answers a question of Bereg. We prove that the number is asymptotically normal, uniformly in $J$ and $K$, with variance
\[
 n^2\Bigl(\e^{-1}-2\e^{-2}+\frac{\rho_J\rho_K}{2\e^2}\Bigr)+O(n),
\]
where $\rho_L$ is $4/n^3$ times the number of $2\times2$ subsquares of $L$. We then superpose a randomly relabelled square with its own conjugates. For the transpose, again for every square, the mean is $(1-\e^{-1})n^2-\e^{-3/2}n+O(1)$, the limit law is normal and the variance is twice as large if $\rho_L\to0$. This answers, up to $O(1)$, a second question of Bereg. If the symbols are exchanged with the rows, the variance can have the order $n^3$; for a uniformly random square we prove a normal law, by means of a theorem of Kopfov\'a, Kwan, Montgomery and Petrova. The proofs are based on moments and small configurations.\leanabstract
\end{abstract}

\maketitle

\input{sections/01-introduction}
\input{sections/02-variance}
\input{sections/03-expansion}
\input{sections/04-configurations}
\input{sections/05-moments}
\input{sections/06-tails}
\input{sections/07-proofs}
\input{sections/08-conjugates}
\input{sections/09-rowsymbol}
\input{sections/10-numerics}
\input{sections/declaration}

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}

%% file: macros.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,xcolor,float}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Var}{Var}

\newcommand{\Lists}{\mathcal{I}}        
\newcommand{\row}{\xi}                  
\newcommand{\col}{\eta}
\newcommand{\lst}{\lambda}
\newcommand{\Gau}{\mathcal{G}}          

%% file: lean-status.tex
\newcommand{\leanabstract}{ The theorem on two fixed squares has been formally verified in Lean.}
\newcommand{\leanstatus}{

\medskip\noindent\emph{Formal verification.} Theorem~\ref{thm:main} and the formula for $\E R$ have been proved formally in Lean~4 with the library Mathlib: the exact mean for every $n$, the variance with the error term $O(n)$, and the convergence of the distribution function of $(R-\E R)/\sqrt{\Var R}$, uniformly on the real line and in $J$ and $K$. The formal proof of the variance is that of Section~\ref{sec:variance}. The formal proof of the normal law is different from the one given here: it reveals one permutation value by value and uses a central limit theorem for martingales. So it confirms the statement, but not the arguments of Sections~\ref{sec:expansion} to~\ref{sec:proofs}. Corollary~\ref{cor:random}, Theorems~\ref{thm:joint}, \ref{thm:conj} and~\ref{thm:rowsymbol} and Corollary~\ref{cor:conj} have not been formalized. The formal statements and proofs are in the folder \path{latin-superposition/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}.}
\newcommand{\originaltool}{Astra~6.3}

\newcommand{\programsplace}{The programs accompany the source files of this paper, in the folder \texttt{program}.}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{The question}
A \emph{Latin square} of order $n$ is an $n\times n$ array filled with $n$ symbols, such that every symbol occurs exactly once in each row and in each column. We number the rows, the columns and the symbols from $1$ to $n$. If $J$ and $K$ are Latin squares of order $n$, let $r(J,K)$ be the number of different pairs $(J(x,y),K(x,y))$, where $(x,y)$ runs over the $n^2$ cells. We have $n\le r(J,K)\le n^2$, and the squares are orthogonal if $r(J,K)=n^2$. Pairs of squares with $r(J,K)=r$ are called \emph{$r$-orthogonal}. Which values $r$ are possible for some pair of squares of order $n$ is known: for $n\ge7$ they are all the integers from $n$ to $n^2$ except $n+1$ and $n^2-1$, by a theorem of Zhu and Zhang \cite{ZZ}, which completed earlier work of several authors.

What is a typical value? Bereg \cite[Section~3]{Bereg} asks for the expected value of $r(J,K)$ for two random Latin squares of order $n$ (we suppose that they are independent), and observes in simulations that it is close to $0.63\,n^2$. This has a short answer.

\begin{remark}\label{rem:mean}
Let $J$ and $K$ be any Latin squares of order $n$, and permute the columns of $K$ by a uniformly random permutation. Then the mean number of different pairs is $n^2(1-D_n/n!)$, where $D_n$ is the number of permutations of $n$ objects without fixed points. Indeed, let $a$ and $b$ be two symbols. In each column of the superposition, the symbol $a$ of the first square is in exactly one row, and so is the symbol $b$ of the second one; this gives two bijections from columns to rows, and one of them is composed with a uniformly random permutation. So the number of cells which contain the pair $(a,b)$ has the law of the number of fixed points of a uniformly random permutation, and it is zero with probability $D_n/n!$. A uniformly random Latin square has the same law if its columns are permuted. So the answer to the question of Bereg is $n^2(1-D_n/n!)$, whose distance from $(1-\e^{-1})n^2$ is less than $n^2/(n+1)!$; and one of the two squares may even be fixed.
\end{remark}

This paper is about the fluctuations around the mean, and about the same questions for a square superposed with one of its own conjugates, for instance with its transpose.

\subsection{Two squares}
Let $J$ and $K$ be two fixed Latin squares of order $n$, and let $U$ and $V$ be independent uniformly random permutations of $\{1,\dots,n\}$. Superpose $J$ and the square $(x,y)\mapsto K(Ux,Vy)$, and let $m_{ab}$ be the number of cells which contain the pair $(a,b)$. We study
\[
 R=\#\{(a,b):m_{ab}>0\}.
\]
An \emph{intercalate} of a Latin square $L$ is a $2\times2$ subsquare: two rows and two columns such that the four cells where they meet contain only two symbols. Let $I_L$ be their number, and
\[
 \rho_L=\frac{4I_L}{n^3}.
\]
A cell and another row are contained in at most one common intercalate, so $I_L\le n^2(n-1)/4$ and $0\le\rho_L<1$. For the addition table of $\F_2^d$, $I_L=n^2(n-1)/4$ and $\rho_L=1-\frac1n$. The table of a group of odd order has no intercalate.

\begin{maintheorem}\label{thm:main}
As $n\to\infty$, uniformly in the Latin squares $J$ and $K$ of order $n$,
\[
 \Var R=n^2\Bigl(\e^{-1}-2\e^{-2}+\frac{\rho_J\rho_K}{2\e^2}\Bigr)+O(n),
\]
and the law of $(R-\E R)/\sqrt{\Var R}$ converges to the standard normal law.
\end{maintheorem}

Here $\E R=n^2(1-D_n/n!)$, and uniformity in the second statement means that the largest distance between the distribution functions, over all pairs of squares, tends to zero. Without the term which contains $\rho_J\rho_K$, the variance is that of the classical occupancy problem, where $n^2$ balls are thrown independently into $n^2$ boxes and one counts the boxes which are not empty. The additional term is visible only if both squares have at least a constant times $n^3$ intercalates. For two copies of the table of $\F_2^d$ the variance is $(\e^{-1}-\frac32\e^{-2})n^2+O(n)$. Squares with so many intercalates exist for every order: Bartlett and, independently, Browning, Cameron and Wanless constructed Latin squares of every order $n$ with at least $\frac18n^3+O(n^2)$ intercalates (we quote this from \cite[Section~1]{KS}), that is with $\rho_L\ge\frac12+O(\frac1n)$.

\begin{maincorollary}\label{cor:random}
Let $J=J_n$ be an arbitrary Latin square of order $n$, and let $K$ be uniformly random among all Latin squares of order $n$. Then, uniformly in $J$, $\Var r(J,K)=(\e^{-1}-2\e^{-2})n^2+O(n)$ and
\[
 \frac{r(J,K)-(1-\e^{-1})n^2}n\Longrightarrow\mathcal N\bigl(0,\e^{-1}-2\e^{-2}\bigr).
\]
\end{maincorollary}

This is also true if $J$ is random and independent of $K$. The corollary follows from the theorem because a uniformly random Latin square has few intercalates, about $n^2/4$, whereas $\rho_K$ compares their number with $n^3$. This number was determined by Kwan, Sah and Sawhney \cite{KSS}, and its fluctuations in \cite{Int}; for us an earlier bound of Kwan and Sudakov \cite{KS} is sufficient.

The method describes more generally the numbers
\[
 N_j=\#\{(a,b):m_{ab}=j\}\qquad(j\ge0),\qquad\text{so that}\quad R=n^2-N_0 .
\]
Let $p_j=\frac1{\e\,j!}$ and $\chi_2(j)=j^2-3j+1$.

\begin{maintheorem}\label{thm:joint}
Suppose that $n\to\infty$ and that the Latin squares $J$, $K$ of order $n$ vary in such a way that $\rho_J\rho_K\to\omega$. Then, for every $l$, the variables $(N_j-\E N_j)/n$, $0\le j\le l$, converge jointly in law to centred Gaussian variables with covariances
\[
 \Gamma_{ij}=p_i\,\ind_{i=j}-p_ip_j\Bigl(1+(i-1)(j-1)-\frac\omega2\,\chi_2(i)\,\chi_2(j)\Bigr),
\]
and their covariances converge to the $\Gamma_{ij}$.
\end{maintheorem}

\subsection{A square and its conjugates}\label{ss:conjresults}
A Latin square $L$ is determined by the set of its $n^2$ triples (row, column, symbol). If we permute the three coordinates of all triples, we get a \emph{conjugate} of $L$. There are five conjugates besides $L$: the transpose $L^{\mathsf T}$, two conjugates given by the cyclic permutations of the coordinates, and two conjugates in which the symbols are exchanged with the rows or with the columns.

Let $L'$ be obtained from $L$ by permuting the rows, the columns and the symbols by three independent uniformly random permutations. If $L$ is uniformly random, $L'$ has the same law as $L$. We superpose $L'$ with a conjugate of $L'$. The two squares are now linked, but for three of the five conjugates there is still a theorem for all squares.

\begin{maintheorem}\label{thm:conj}
As $n\to\infty$, uniformly in the Latin square $L$ of order $n$, the following is true.
\begin{enumerate}
\item[(a)] If $L''$ is one of the two conjugates of $L'$ given by the cyclic permutations of the coordinates, then $r(L',L'')$ has the law of the variable $R$ of Theorem~\ref{thm:main} for $J=L$ and for a conjugate $K$ of $L$. So it is asymptotically normal, with mean $n^2(1-D_n/n!)$ and variance
\[
 n^2\Bigl(\e^{-1}-2\e^{-2}+\frac{\rho_L^2}{2\e^2}\Bigr)+O(n).
\]
\item[(b)] For the transpose,
\begin{align*}
 \E r(L',L'^{\mathsf T})&=(1-\e^{-1})n^2-\e^{-3/2}n+O(1),\\
 \Var r(L',L'^{\mathsf T})&=n^2\bigl(2(\e^{-1}-2\e^{-2})+\e^{-2}\rho_L^2+o(1)\bigr),
\end{align*}
and $r(L',L'^{\mathsf T})$ is asymptotically normal.
\end{enumerate}
\end{maintheorem}

For the transpose, only one random permutation remains after a change of names, but it acts on the rows and on the columns. For the last two conjugates there is also only one, and it acts on one side only. Then the structure of $L$ is visible, and uniformity in $L$ is no longer possible.

\begin{maintheorem}\label{thm:rowsymbol}
Let $L''$ be one of the two conjugates of $L'$ in which the symbols are exchanged with the rows or with the columns, and let $n\to\infty$ in (b) and~(c).
\begin{enumerate}
\item[(a)] For every $L$, the mean of $r(L',L'')$ is $n^2(1-D_n/n!)$.
\item[(b)] If $L$ is the addition table of an abelian group of order $n$, then $\Var r(L',L'')=(\e^{-1}-2\e^{-2})n^3+O(n^2)$.
\item[(c)] If $L$ is uniformly random, then $\Var r(L',L'')=(\e^{-1}-2\e^{-2}+o(1))n^2$ and
\[
 \frac{r(L',L'')-(1-\e^{-1})n^2}n\Longrightarrow\mathcal N\bigl(0,\e^{-1}-2\e^{-2}\bigr).
\]
\end{enumerate}
\end{maintheorem}

Part (c) depends on a recent theorem of Kopfov\'a, Kwan, Montgomery and Petrova \cite[Theorem~1.1]{KKMP}, which gives the asymptotic probability that a random Latin square contains a given small partial Latin square. Apart from the corresponding part of Corollary~\ref{cor:conj}, the other results do not depend on it. Part (b) shows that a condition on $L$ is necessary: the variance has a larger order for the table of an abelian group, although the mean is the same.

\begin{maincorollary}\label{cor:conj}
Let $L$ be a uniformly random Latin square of order $n$. Then
\[
 \E r(L,L^{\mathsf T})=(1-\e^{-1})n^2-\e^{-3/2}n+O(1),
\]
and, as $n\to\infty$,
\[
 \frac{r(L,L^{\mathsf T})-(1-\e^{-1})n^2}n\Longrightarrow\mathcal N\bigl(-\e^{-3/2},\,2(\e^{-1}-2\e^{-2})\bigr).
\]
For the four other conjugates the mean is $n^2(1-D_n/n!)$ and the limit law is $\mathcal N(0,\e^{-1}-2\e^{-2})$. In all cases the variances, divided by $n^2$, converge to those of the limit laws.
\end{maincorollary}
\begin{proof}
For the exchange of the symbols with the rows or the columns this is Theorem~\ref{thm:rowsymbol}. In the other cases we apply Theorem~\ref{thm:conj} given $L$. The conditional mean does not depend on $L$, up to $O(1)$, and $\rho_L$ is at most $1$ and tends to zero in probability (see the proof of Corollary~\ref{cor:random}).
\end{proof}

\subsection{The questions of Bereg}\label{ss:bereg}
Bereg also asks for the expected value of $r(L,L^{\mathsf T})$ for a random square $L$ \cite[Section~4]{Bereg}. Corollary~\ref{cor:conj} gives it up to $O(1)$. The numerical values in \cite[Table~3]{Bereg}, for $5\le n\le20$, divided by $n^2$, are close to $0.395$ for $n=10$ and to $0.38$ for $n=20$, whereas the corollary gives a limit $1-\e^{-1}\approx0.632$. The column of the table seems to contain the mean of $n^2-r(L,L^{\mathsf T})$, the number of pairs which do not appear. For $n=5$ this is confirmed by an exact enumeration: over all Latin squares of order $5$ the mean of $r(L,L^{\mathsf T})$ is $\frac{575}{42}\approx13.690$ and the mean of $25-r(L,L^{\mathsf T})$ is $\frac{475}{42}\approx11.310$, and the table has $11.2769$, from $10\,000$ random squares. With this reading all sixteen values of the table agree well with the corollary: they exceed $\e^{-1}n^2+\e^{-3/2}n$ by less than $1$ (see Section~\ref{sec:numerics}).

\subsection{Credits and related work}\label{ss:credit}
We have found no earlier result on the variance or on the limit law of $r(J,K)$, for fixed or for random squares, nor on the mean for a square and its transpose; our search was not exhaustive. Bereg asks only for the means. Latin squares with $r(L,L^{\mathsf T})=r$ are called \emph{$r$-self-orthogonal}. The possible values of $r$ have been studied by Xu and Chang \cite{XC} and by Zhang \cite{Zh}, and a recent preprint of Davarashvili \cite{Dav} announces a solution of the last open case. For the existence of squares with a given value of $r$ for the exchange of rows and symbols, called $(3,2,1)$-conjugate $r$-orthogonal squares, see Xu and Lan \cite{XL}. These papers concern the existence of squares, not random ones. Limit theorems for statistics of random permutations go back to Hoeffding \cite{Hoe}; see Bolthausen \cite{Bol} for a rate of convergence, and Zhao, Bai, Chao and Liang \cite{ZBCL} for sums over pairs of indices. They do not seem to apply here: $R$ is not a sum over the cells, nor over the pairs of cells, and it depends on two permutations which act on the two coordinates. We know the papers \cite{ZZ,XC,Zh,Dav,XL,Hoe,Bol,ZBCL} only through their titles, abstracts or reviews.
\leanstatus

\subsection{The idea}\label{ss:idea}
The number of cells which contain a given pair has approximately a Poisson law of mean one. By inclusion and exclusion, $n^2-R$ is the alternating sum of the numbers $\frac1{k!}F_k$, where $F_k$ counts the ordered $k$-tuples of different cells which contain the same pair. For $k=1$ this number is constant. For $k=2$ one counts pairs of cells which have the same symbol in both squares. Here the intercalates enter. Two cells $(x,y)$, $(x',y')$ in different rows and columns, with the same symbol in $J$ and in $K$ (after the permutations), and the two opposite cells $(x,y')$, $(x',y)$ are placed on the same two rows and columns, and in an intercalate the second pair of cells also has equal symbols. So the two events are positively correlated if intercalates are frequent in both squares, and only then.

To prove a limit law, we replace the indicator functions of the symbols by centred functions, whose sums over each row, over each column and over all symbols are zero. Then the moments are sums over configurations of rows, columns and symbols in which nothing occurs only once. The number of free choices is limited by the number of times that a new row, column or symbol can be discovered without closing something, and we show that only two sorts of configurations survive: two lists of cells which coincide, and the two diagonals of a rectangle. The first ones give a Gaussian law, and the second ones give the term $\rho_J\rho_K$. For the variance alone there is a shorter way, which also gives the better error term: given one of the two permutations, the covariance of the events that two given pairs are missing depends, up to a small error, only on one number of coincidences (Section~\ref{sec:variance}).

For a square and its transpose there is a single random permutation, which acts on the rows and on the columns at the same time. The same configurations appear, but now in one square, and they must be symmetric. There are two ways to pair two lists instead of one, so the variance is doubled; and a list can be paired with its own mirror image, which shifts the mean. For the exchange of rows and symbols the moments involve counts of configurations in $L$ which are not controlled by their size only, and we take the mean over a random $L$.

\subsection{Conventions}
$(m)_k=m(m-1)\cdots(m-k+1)$, with $(m)_0=1$. We write $\norm X_2=(\E X^2)^{1/2}$ for a random variable. Constants $C$ may change from line to line; they never depend on $n$ or on the squares $J$, $K$, $L$. An index as in $C_k$ or $O_k$ indicates a dependence on $k$.

%% file: sections/02-variance.tex
\section{The variance}\label{sec:variance}

\subsection{Targets}\label{ss:targets}
Fix the permutation $U$. Let $p=(a,b)$ be a pair of symbols. In each column $y$ of $J$ the symbol $a$ is in one row $x$, and in the row $Ux$ of $K$ the symbol $b$ is in one column, which we call $\sigma_p(y)$. So $\sigma_p$ is a permutation of $\{1,\dots,n\}$, which we call the \emph{target} of $p$, and
\begin{equation}\label{eq:target}
 m_p=\#\{y:V(y)=\sigma_p(y)\}.
\end{equation}
These $n^2$ permutations have the following property: for all $y$ and $z$ there are exactly $n$ pairs $p$ with $\sigma_p(y)=z$, one for each $a$. We call a family of $n^2$ permutations with this property a \emph{target system}. In this section we suppose only this, until we return to the squares in Section~\ref{ss:coinc}. Let $N_0$ be the number of $p$ with $m_p=0$; in our case $N_0=n^2-R$. For two pairs $p$, $q$ let
\[
 w_{pq}=\#\{y:\sigma_p(y)=\sigma_q(y)\}.
\]
Then $\sum_qw_{pq}=n^2$ for every $p$, and since $w_{pp}=n$,
\begin{equation}\label{eq:sumw}
 \sum_{p\ne q}w_{pq}=n^4-n^3 .
\end{equation}
It is this identity, true for every $U$, which makes the terms of order $n^3$ disappear in the variance.

\subsection{Avoiding two permutations}

\begin{lemma}\label{lem:two}
Let $\sigma,\tau$ be permutations of $\{1,\dots,n\}$ with $\sigma(y)=\tau(y)$ for exactly $w$ values of $y$, and let $V$ be a uniformly random permutation. The probability that $V(y)\notin\{\sigma(y),\tau(y)\}$ for all $y$ is
\[
 \e^{-2}\Bigl(1+\frac{w-1}n+\frac{w(w-1)-1}{2n^2}\Bigr)+O\Bigl(\frac{(1+w)^3}{n^3}\Bigr).
\]
\end{lemma}
\begin{proof}
By inclusion and exclusion the probability is $\sum_k(-1)^kr_k/(n)_k$, where $r_k$ is the number of sets of $k$ pairs $(y,y')$ with $y'\in\{\sigma(y),\tau(y)\}$, in which all the $y$ are different and all the $y'$ are different. Call $y$ common if $\sigma(y)=\tau(y)$. Such a set consists of common $y$, and of other $y$ for each of which $\sigma$ or $\tau$ is chosen. The only possible conflict is that $\sigma$ is chosen for $y$ and $\tau$ for $\kappa y$, where $\kappa=\tau^{-1}\sigma$. Let $c_z$ be the number of sets $Z$ of $z$ elements which are not common, with $Z\cap\kappa Z=\varnothing$. Inclusion and exclusion over the set $Z$ of the conflicts gives
\[
 \sum_kr_kX^k=\sum_z(-1)^zc_zX^{2z}(1+X)^w(1+2X)^{n-w-2z}=\sum_{z,j}(-1)^{z+j}c_z\binom wjX^{2z+j}(1+2X)^{n-2z-j},
\]
where we have written $1+X=(1+2X)-X$. Replace $X^k$ by $(-1)^k/(n)_k$. Since $(n)_{m+k}=(n)_m(n-m)_k$, the polynomial $X^m(1+2X)^{n-m}$ becomes $(-1)^me_{n-m}/(n)_m$, where $e_l=\sum_{k\le l}(-2)^k/k!$. So the probability is
\[
 \sum_{z,j\ge0}(-1)^zc_z\binom wj\frac{e_{n-2z-j}}{(n)_{2z+j}} .
\]
We have $|e_l|\le\e^2$, $c_z\le n^z/z!$ and $(n)_m\ge(n/\e)^m$. So the terms with $z+j\ge3$ add up to at most $\e^2\sum_{s\ge3}\frac{t^s}{s!}=O(t^3)$ with $t=(\e^2+\e w)/n=O(1)$. In the other terms we may replace $e_l$ by $\e^{-2}$. Divided by $\e^{-2}$, and up to $O((1+w)^3/n^3)$, they are: $1$ and $\frac wn$ for $z=0$, $j\le1$; $\frac{w(w-1)}{2n^2}$ for $(z,j)=(0,2)$; $-\frac{n-w}{n(n-1)}=-\frac1n-\frac1{n^2}+\frac w{n^2}$ for $(1,0)$; $-\frac w{n^2}$ for $(1,1)$; and $\frac1{2n^2}$ for $(2,0)$, because $c_2=\frac12n^2+O((1+w)n)$. The sum is the formula of the lemma.
\end{proof}

\begin{lemma}\label{lem:condvar}
For every target system, and a uniformly random permutation $V$,
\[
 \Var N_0=n^2\bigl(\e^{-1}-\tfrac52\e^{-2}\bigr)+\frac1{2\e^2n^2}\sum_{p\ne q}w_{pq}(w_{pq}-1)+O\Bigl(n+\frac1{n^3}\sum_{p\ne q}(1+w_{pq})^3\Bigr).
\]
\end{lemma}
\begin{proof}
Let $d=D_n/n!=\e^{-1}+O(1/(n+1)!)$. Each $m_p$ has the law of the number of fixed points of a uniformly random permutation, so $\PP(m_p=0)=d$ and $\Var N_0=n^2(d-d^2)+\sum_{p\ne q}(\PP(m_p=m_q=0)-d^2)$. By Lemma~\ref{lem:two} the last sum is
\[
 \e^{-2}\sum_{p\ne q}\Bigl(\frac{w_{pq}-1}n+\frac{w_{pq}(w_{pq}-1)}{2n^2}-\frac1{2n^2}\Bigr)
\]
up to the error terms. By \eqref{eq:sumw} we have $\sum_{p\ne q}(w_{pq}-1)=(n^4-n^3)-(n^4-n^2)=-n^3+n^2$. So the first and the last term give together $-\frac32\e^{-2}n^2+O(n)$.
\end{proof}

\subsection{Coincidences between targets}\label{ss:coinc}
We return to the squares $J$, $K$ and to the targets of Section~\ref{ss:targets}, which depend on $U$. If $p\ne q$ have a common coordinate, then $w_{pq}=0$.

\begin{lemma}\label{lem:w}
For every fixed $j$ we have $\E(w_{pq})_j=O_j(1)$, uniformly in $p\ne q$.
\end{lemma}
\begin{proof}
Let $p=(a,b)$ and $q=(a',b')$; we may suppose that $a\ne a'$ and $b\ne b'$. Let $f$ be the permutation of the rows of $J$ which maps the row of $a$ to the row of $a'$, in each column of $J$. Define $f'$ in the same way for $b$, $b'$ and $K$. These permutations have no fixed point, and $w_{pq}$ is the number of the rows $x$ with $f'(Ux)=Uf(x)$. Consider $j$-tuples $(x_1,\dots,x_j)$ of different rows. The arrows $x_i\to f(x_i)$ form a directed graph. Classify the $j$-tuples according to the pairs $(i,i')$ with $f(x_i)=x_{i'}$. Let the graph have $c$ components and $v$ vertices in a given class. A tuple in the class is determined by one vertex of each component, so there are at most $n^c$ of them. In the same way there are at most $n^c$ ways to place the graph, with its numbered arrows, on arrows $z\to f'(z)$. The map $U$ sends the $v$ vertices to prescribed places with probability $1/(n)_v$. Since $f$ has no fixed point, $v\ge2c$. So each class contributes at most $n^{2c}/(n)_v=O_j(1)$.
\end{proof}

\begin{lemma}\label{lem:H}
$\displaystyle\E\sum_{p\ne q}w_{pq}(w_{pq}-1)=n^4(1+\rho_J\rho_K)+O(n^3).$
\end{lemma}
\begin{proof}
Let $\mathcal Q_J$ be the set of the quadruples $(y,y',a,a')$ of two different columns and two different symbols. Such a quadruple determines the rows $\theta=(x,x',z,z')$ of $J$ with
\[
 J(x,y)=a,\quad J(x',y)=a',\quad J(z,y')=a,\quad J(z',y')=a' .
\]
Define $\mathcal Q_K$ in the same way. The sum in the lemma counts the pairs in $\mathcal Q_J\times\mathcal Q_K$ such that $U$ maps the rows $\theta$ of the first element to those of the second one: the second element is formed by the two values $\sigma_p(y)=\sigma_q(y)$ and $\sigma_p(y')=\sigma_q(y')$ and by the symbols $b$, $b'$. We have $x\ne x'$, $z\ne z'$, $x\ne z$ and $x'\ne z'$. So the only possible equalities are $x=z'$ and $x'=z$. In $\mathcal Q_J$ there are at most $n^3$ quadruples with a given one of these equalities, because the common row and $y$, $y'$ determine $a$ and $a'$. Both equalities hold exactly if the two rows and the two columns form an intercalate, and each intercalate gives four quadruples; so there are $4I_J=\rho_Jn^3$ of them. Hence $n^4+O(n^3)$ quadruples have four different rows. If there are $h$ different rows, $U$ maps them to prescribed rows with probability $1/(n)_h$. So the expectation is
\[
 \frac{(n^4+O(n^3))^2}{(n)_4}+O\Bigl(\frac{n^6}{(n)_3}\Bigr)+\frac{\rho_J\rho_Kn^6}{(n)_2}.\qedhere
\]
\end{proof}

\emph{Proof of the variance formula in Theorem~\ref{thm:main}.} The mean $\E[R\,|\,U]=n^2(1-D_n/n!)$ does not depend on $U$, so $\Var R=\E\Var(R|U)$. By Lemma~\ref{lem:w} we have $\E(1+w_{pq})^3=O(1)$ for $p\ne q$. So Lemmas~\ref{lem:condvar} and~\ref{lem:H} give
\[
 \Var R=n^2\Bigl(\e^{-1}-\frac52\e^{-2}+\frac{1+\rho_J\rho_K}{2\e^2}\Bigr)+O(n).\qed
\]

%% file: sections/03-expansion.tex
\section{Factorial sums and centred sums}\label{sec:expansion}

For $k\ge0$ let
\[
 F_k=\sum_{a,b}(m_{ab})_k .
\]
It is the number of $k$-tuples of different cells whose $k$ pairs of symbols are equal. As $\sum_k(-1)^k\binom mk$ is $1$ for $m=0$ and $0$ for $m\ge1$,
\begin{equation}\label{eq:sieve}
 n^2-R=\sum_{k\ge0}\frac{(-1)^k}{k!}F_k .
\end{equation}
By Remark~\ref{rem:mean} each $m_{ab}$ has the law of the number of fixed points of a uniformly random permutation, so
\begin{equation}\label{eq:factorial}
 \E(m_{ab})_k=1\quad(0\le k\le n),\qquad\E F_k=n^2\quad(0\le k\le n).
\end{equation}

For a finite set $D$ let $\Lists_D$ be the set of the families $e=(e_j)_{j\in D}$ of cells $e_j=(x_j,y_j)$ such that the rows $x_j$ are different and the columns $y_j$ are different. The centred indicator functions of the symbols are
\[
 h_a(x,y)=\ind_{J(x,y)=a}-\frac1n,\qquad g_b(x,y)=\ind_{K(x,y)=b}-\frac1n .
\]
For fixed values of two of the three variables $a,x,y$, the sum of $h_a(x,y)$ over the third one is zero, and
\begin{equation}\label{eq:line}
 \sum|h_a(x,y)|=2\Bigl(1-\frac1n\Bigr)\le2\qquad\text{over any one of the three variables};
\end{equation}
the same is true for $g$. For families of cells let $A(e)=\sum_a\prod_jh_a(e_j)$ and $B(e)=\sum_b\prod_jg_b(e_j)$, and let $We$ be the family of the cells $(Ux_j,Vy_j)$. For finite sets $S,S'$ put
\[
 Y_{S,S'}=\sum_{e\in\Lists_{S\cup S'}}A\bigl((e_j)_{j\in S}\bigr)\,B\bigl(((We)_j)_{j\in S'}\bigr),\qquad Z_k=Y_{\{1,\dots,k\},\{1,\dots,k\}} .
\]

\begin{lemma}\label{lem:expansion}
Let $k\ge2$ be fixed. Then
\[
 F_k-\E F_k=\sum_{S,S'}\Bigl(1+O_k\Bigl(\frac1n\Bigr)\Bigr)n^{-|S\triangle S'|}\bigl(Y_{S,S'}-\E Y_{S,S'}\bigr),
\]
where $S$ and $S'$ run over the subsets of $\{1,\dots,k\}$ with at least two elements, and $S\triangle S'$ is their symmetric difference.
\end{lemma}
\begin{proof}
Cells with the same symbol in $J$ are in different rows and columns. So
\[
 F_k=\sum_{e\in\Lists_{\{1,\dots,k\}}}\sum_a\prod_{j=1}^k\Bigl(h_a(e_j)+\frac1n\Bigr)\cdot\sum_b\prod_{j=1}^k\Bigl(g_b((We)_j)+\frac1n\Bigr).
\]
Expand the two products. The term in which $h_a$ is taken for $j\in S$ and $g_b$ for $j\in S'$ is $n^{-(k-|S|)-(k-|S'|)}$ times a sum over $e$ which depends only on the cells $e_j$, $j\in D=S\cup S'$. The other cells can be chosen in $((n-|D|)_{k-|D|})^2$ ways. Since $|S|+|S'|-2|D|=-|S\triangle S'|$, this term is
\[
 \bigl(n^{-(k-|D|)}(n-|D|)_{k-|D|}\bigr)^2\,n^{-|S\triangle S'|}\,Y_{S,S'} .
\]
If $S$ has one element, then $A=0$, because $\sum_ah_a(x,y)=0$. If $S$ is empty, then $A=n$, and $Y_{S,S'}$ is not random, since $W$ permutes $\Lists_{S'}$. The same is true for $S'$. Subtract the means.
\end{proof}

We shall see that $Z_k$ has order $n$, and that the terms with $S\ne S'$ are negligible.

%% file: sections/04-configurations.tex
\section{Configurations}\label{sec:conf}

\subsection{Definitions}
A \emph{configuration} $H$ consists of a finite set $P$ of \emph{positions}, of three finite sets, whose elements are called the rows, the columns and the lists of $H$, and of a row $\row(p)$, a column $\col(p)$ and a list $\lst(p)$ for each $p\in P$, such that every row, column and list is used, every list contains at least two positions, and
\begin{equation}\label{eq:matching}
 \text{two different positions of the same list have different rows and different columns.}
\end{equation}
The rows, columns and lists are the \emph{vertices} of $H$, and $N_H$ is their number. The \emph{degree} of a vertex is the number of positions which contain it. The \emph{edge} of a position is the set of its row, its column and its list. By \eqref{eq:matching} different positions of $H$ have different edges. Let
\[
 A(H)=\sum_{x,y,a}\prod_{p\in P}h_{a(\lst(p))}\bigl(x(\row(p)),y(\col(p))\bigr),
\]
where $x$ and $y$ run over the injective maps from the set of rows, respectively of columns, of $H$ to $\{1,\dots,n\}$, and $a$ runs over all maps from the set of lists to the set of symbols. Let $A_0(H)$ be the same sum over all maps $x,y,a$, injective or not. Define $B(H)$, $B_0(H)$ with $g$ in place of $h$.

In this section, constants depend only on $|P|$, and all statements on $A$ are also valid for $B$, since $J$ is arbitrary.

\subsection{Explorations}
We regard $H$ as a hypergraph with the edges above. An \emph{exploration} of a connected hypergraph is a sequence of edges such that each edge after the first one meets the union of the previous ones and is not contained in it, and such that all vertices are covered at the end. A \emph{single step} is a step which adds exactly one vertex; the other steps after the first edge add two vertices. Every sequence which satisfies the first condition can be continued to an exploration, because the hypergraph is connected.

\begin{lemma}\label{lem:bounds}
Let $H$ be a configuration.
\begin{enumerate}
\item[(a)] $A(H)=A_0(H)+O(n^{(N_H-1)/2})$ and $A_0(H)=O(n^{N_H/2})$.
\item[(b)] If a row or a column of $H$ has degree $1$, then $A_0(H)=0$. If a connected component of $H$ has an exploration with at least two single steps, then $A_0(H)=O(n^{(N_H-1)/2})$.
\end{enumerate}
\end{lemma}
\begin{proof}
By inclusion and exclusion over the coincidences between the values of $x$ and between those of $y$, $A(H)$ is a linear combination, with coefficients which depend only on $H$, of sums $A_0(H')$, where $H'$ is obtained from $H$ by identifying some rows with each other and some columns with each other; the coefficient of $A_0(H)$ is $1$. In $H'$ different positions may have the same edge, and \eqref{eq:matching} may fail. The definition of $A_0$ still makes sense, and the degrees still count the positions.

If a row or a column of $H'$ has degree $1$, the sum over its value is zero, so $A_0(H')=0$. Now suppose that all rows and columns of $H'$ have degree at least $2$; this is true for the lists by definition. Let $t=N_H-N_{H'}$.

\emph{Bound for one component.} Consider a component of the hypergraph $H'$ with $N'$ vertices, and an exploration of it with $j$ single steps. In the corresponding factor of $A_0(H')$ keep one factor $|h|$ for each edge of the exploration, and bound the other ones by $1$. Sum over the values of the vertices in the inverse order of their discovery. By \eqref{eq:line} a single step costs a factor at most $2$, a step which adds two vertices at most $2n$, and the first edge at most $2n^2$. If $l$ steps add two vertices, then $N'=3+2l+j$. So the factor is $O(n^{2+l})=O(n^{(N'+1-j)/2})$.

\emph{Single steps.} Consider the incidence graph of the component: its vertices are the vertices and the edges of the component, where each edge is taken once even if several positions have it. Suppose that this graph has a cycle. Then the component has an exploration with a single step. Indeed, take a shortest cycle. It passes through $g\ge2$ edges $e_1,\dots,e_g$, and through vertices $w_i\in e_i\cap e_{i+1}$ (indices modulo $g$). If $g=2$, then $e_1$ and $e_2$ share exactly two vertices, and we start with these two edges. If $g\ge3$, let $p_i$ be the third vertex of $e_i$. The $2g$ vertices $w_i$, $p_i$ are different. For if $p_i=w_j$, the cycle would be divided into two cycles which pass through $g+1$ edges altogether, and if $p_i=p_j$ with $i\ne j$, into two cycles which pass through $g+2$ edges altogether; one of them would be shorter than $g$, as $g+2<2g$. So if we start with $e_1,\dots,e_g$, each of the edges $e_2,\dots,e_{g-1}$ adds two vertices, and $e_g$ adds only $p_g$.

Suppose now that the incidence graph is a tree. Its leaves are vertices of $H'$. A leaf is contained in one edge only, but its degree is at least $2$, so two different positions $p,p'$ have this edge. In $H$ they were in the same list, hence in different rows and in different columns. So at least one identification of rows and one of columns took place in this component.

Let $c$ be the number of components of $H'$ whose incidence graph is a tree. We have shown that $2c\le t$, and the product of the bounds for the components gives
\begin{equation}\label{eq:quotient}
 |A_0(H')|\le Cn^{(N_H-t+c)/2} .
\end{equation}

If $H'=H$, then $t=c=0$, and we get the second statement of (a). If a component has an exploration with two single steps, we gain a factor $n^{-1/2}$. This proves (b). If $t\ge1$, then $t-c\ge t/2>0$, and $t-c$ is an integer, so $|A_0(H')|\le Cn^{(N_H-1)/2}$. This proves the first statement of (a).
\end{proof}

\subsection{The special configurations}
We call a connected configuration \emph{special} if it has exactly two lists, and if either
\begin{itemize}
\item[(i)] the two lists have the same pairs (row, column), which are $k\ge2$ pairs without common row or column; or
\item[(ii)] there are two rows and two columns, and each list consists of two positions, on the two diagonals of the rectangle formed by them, one diagonal for each list.
\end{itemize}

\begin{lemma}\label{lem:special}
Let $H$ be a connected configuration in which all rows and columns have degree at least $2$. If no exploration of $H$ has two single steps, then $H$ is special.
\end{lemma}
\begin{proof}
We use the following observation.
\begin{equation}\label{eq:twins}
 \parbox{.86\textwidth}{If the last step of an exploration adds two vertices $u$ and $v$, then every edge which contains one of them contains both, and one of them is a row and the other one a column.}
\end{equation}
Indeed, if an edge $f$ contains $u$ but not $v$, replace the last step by the edge $f$, which adds only $u$, followed by the old last edge, which adds only $v$; this exploration has two single steps. So $u$ and $v$ are contained in the same edges. There are at least two of them. If $u$ or $v$ were a list, two positions of this list would share a row or a column, against \eqref{eq:matching}.

\emph{First case: two edges share two vertices.} By \eqref{eq:matching} these are a row $\row_0$ and a column $\col_0$; let $\lst,\lst'$ be the lists of the two edges. Start an exploration $e_1,\dots,e_s$ of $H$ with them. Its second step is a single step, so all later steps add two vertices. We show by descending induction on $i\ge3$ that the vertices $u,v$ added by $e_i$ are a row and a column which are contained in the same edges of $H$. Let $V_i$ be the union of $e_1,\dots,e_i$. By induction, an edge which is not contained in $V_i$ contains a row and a column which are added later. So all the edges which contain a row or a column of $V_i$ are contained in $V_i$. If an edge $f\subset V_i$ contained $u$ but not $v$, or $v$ but not $u$, then $e_1,\dots,e_{i-1},f,e_i,\dots,e_s$ would be an exploration with three single steps. So $u$ and $v$ are contained in the same edges among those in $V_i$. One of them is not a list, so it is contained in at least two edges, which are all contained in $V_i$ and contain the other one; by \eqref{eq:matching} the other one is not a list either. This proves the claim. Hence the only lists of $H$ are $\lst$ and $\lst'$. Each pair of vertices added after the second step is a row and a column which are contained in the same edges, at least two; so these edges are exactly the two edges with the lists $\lst$ and $\lst'$. An edge which contains $\row_0$ cannot contain a column added later, since it would contain the row added at the same time. So it contains $\col_0$, and conversely. We have found the configuration (i); as a list contains at least two positions, $k\ge2$.

\emph{Second case: two different edges share at most one vertex.} By \eqref{eq:twins} no exploration ends with a step which adds two vertices. All degrees are at least $2$, so the incidence graph has a cycle. Take a shortest one, with the notation of the proof of Lemma~\ref{lem:bounds}; here $g\ge3$. The exploration which starts with $e_1,\dots,e_g$ has a single step at $e_g$. If it had further steps, the last one would add two vertices, which is impossible. So the vertices of $H$ are $w_1,\dots,w_g,p_1,\dots,p_g$. The vertex $p_1$ is contained in an edge $f$ which is not one of the $e_i$.

If a vertex of $f$ is in $e_i$ and another one is in $e_j$, then $f$ and the part of the cycle between $e_i$ and $e_j$ form a cycle through at most $d+2$ edges, where $d$ is the distance between $i$ and $j$ modulo $g$; so $d+2\ge g$. As $d\le g/2$, we get $g\le4$. If $g=4$, then $d=2$ for all choices of $i$ and $j$. This excludes the vertices $w_i$, which are in the two edges $e_i$ and $e_{i+1}$: one of these is at distance at most $1$ from any $e_j$. So $f$ consists of three vertices $p_i$ whose indices are two by two at distance $2$ modulo $4$, which is impossible. So $g=3$. An edge different from $e_1,e_2,e_3$ does not contain a vertex $w_i$, because its two other vertices would not be in $e_i\cup e_{i+1}$, and only one vertex is not in this set. So the only further edge is $\{p_1,p_2,p_3\}$, and $H$ has six vertices, all of degree $2$, and four edges. Each edge contains one row, one column and one list, so there are two of each. The two edges of a list occupy a diagonal of the rectangle, by \eqref{eq:matching}, and the two lists do not occupy the same diagonal, because no two edges share two vertices. This is the configuration (ii).
\end{proof}

\begin{lemma}\label{lem:values}
\begin{enumerate}
\item[(a)] For a configuration of type (i) with $k$ pairs, $A_0(H)=n(n-1)^k+(-1)^kn(n-1)=n^{k+1}(1+O_k(\frac1n))$.
\item[(b)] For a configuration of type (ii), $A_0(H)=4I_J=\rho_Jn^3$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For two symbols $a,a'$ of $J$ we have $\sum_{x,y}h_a(x,y)h_{a'}(x,y)=n\ind_{a=a'}-1$. Raise this to the power $k$ and sum over $a$ and $a'$.

(b) Since $\sum_ah_a(e)h_a(e')=\ind_{J(e)=J(e')}-\frac1n$ for two cells $e,e'$, we have
\[
 A_0(H)=\sum_{x,x',y,y'}\Bigl(\ind_{J(x,y)=J(x',y')}-\frac1n\Bigr)\Bigl(\ind_{J(x,y')=J(x',y)}-\frac1n\Bigr).
\]
Each of the two equalities alone has $n^3$ solutions. Both are true for the $n^2$ quadruples with $x=x'$ and $y=y'$, for no other quadruple with $x=x'$ or $y=y'$, and otherwise if the two rows and the two columns form an intercalate; each intercalate is counted four times. So $A_0(H)=4I_J+n^2-\frac{2n^3}n+\frac{n^4}{n^2}=4I_J$.
\end{proof}

%% file: sections/05-moments.tex
\section{Moments of the centred sums}\label{sec:moments}

\begin{proposition}\label{prop:moments}
Let $k_1,\dots,k_r\ge2$ be fixed. Then
\[
 \E\prod_{i=1}^r\frac{Z_{k_i}}n=\sum_{\pi}\prod_{\{i,i'\}\in\pi}k_i!\,\bigl(1+\rho_J\rho_K\ind_{k_i=2}\bigr)+O(n^{-1/2}),
\]
where $\pi$ runs over the partitions of $\{1,\dots,r\}$ into pairs $\{i,i'\}$ with $k_i=k_{i'}$. The constant in $O$ depends only on $k_1,\dots,k_r$, and $n$ is supposed to be at least $k_1+\dots+k_r$.
\end{proposition}
\begin{proof}
The positions are the pairs $(i,j)$ with $1\le j\le k_i$, and the position $(i,j)$ is in the list $i$. Expand the product of the sums $Z_{k_i}$. A term is given by a cell for each position. Group the terms according to the coincidences between the rows of these cells and between their columns. A pattern of coincidences is a configuration $H$ with the lists $1,\dots,r$; condition \eqref{eq:matching} is satisfied, since the rows and the columns in each family of $\Lists$ are different. Let $H$ have $u$ rows and $v$ columns. As $U$ and $V$ are independent and uniformly random, the images of $u$ given rows and $v$ given columns are uniformly random among the $(n)_u(n)_v$ possible ones. So
\begin{equation}\label{eq:exact}
 \E\prod_iZ_{k_i}=\sum_H\frac{A(H)B(H)}{(n)_u(n)_v} .
\end{equation}
Here $n^r(n)_u(n)_v=n^{N_H}(1+O(\frac1n))$. By Lemma~\ref{lem:bounds}(a) the term of $H$, divided by $n^r$, is $n^{-N_H}A_0(H)B_0(H)+O(n^{-1/2})$, and by part (b) of the lemma this is $O(n^{-1/2})$ unless all rows and columns of $H$ have degree at least $2$ and no component of $H$ has an exploration with two single steps. By Lemma~\ref{lem:special} all components are then special. Each of them contains two lists, of the same length, so $H$ defines a partition $\pi$ as in the statement. The numbers $A_0(H)$ and $B_0(H)$ are products over the components. Consider a pair $\{i,i'\}$ of lists of length $k$. For the type (i) there are $k!$ ways to identify the positions of the two lists, the component has $2k+2$ vertices, and by Lemma~\ref{lem:values} it contributes the factor $1+O(\frac1n)$. For the type (ii), which occurs only if $k=2$, there are two ways to order the second diagonal, the component has six vertices, and it contributes the factor $\rho_J\rho_K$.
\end{proof}

For $r=1$ and $r=2$ the proposition gives
\begin{equation}\label{eq:Z}
 \E Z_k=O_k(n^{1/2}),\qquad\norm{Z_k}_2=O_k(n).
\end{equation}

\begin{lemma}\label{lem:mixed}
Let $S\ne S'$ be finite sets with at least two elements, and $q=|S\triangle S'|$. Then $\norm{Y_{S,S'}}_2=O(n^{q+3/4})$, where the constant depends only on the sizes of $S\setminus S'$, $S'\setminus S$ and $S\cap S'$.
\end{lemma}
\begin{proof}
Let $D=S\cup S'$. The square of $Y_{S,S'}$ is a sum over cells for the positions in $\{1,2\}\times D$. Group the terms according to the coincidences of rows and of columns; let there be $u$ different rows and $v$ different columns. Then
\[
 \E Y_{S,S'}^2=\sum\frac{A^*B^*}{(n)_u(n)_v},
\]
where the sum is over the patterns, $A^*$ is the sum over injective choices of the $u$ rows and $v$ columns of the product of the two factors $A$, which contains only the positions in $\{1,2\}\times S$, and $B^*$ is defined in the same way with $S'$. Let $u_S$, $v_S$ be the numbers of rows and of columns which contain a position in $\{1,2\}\times S$. The other rows and columns can be chosen freely, in at most $n^{u-u_S+v-v_S}$ ways, and the rest of the sum is $A(H_S)$ for a configuration $H_S$ with $u_S+v_S+2$ vertices. So by Lemma~\ref{lem:bounds}(a), $|A^*|\le Cn^{u+v-\frac12(u_S+v_S)+1}$. The same is true for $B^*$ with $S'$. Let $u_1$ be the number of the rows which contain positions in $\{1,2\}\times S$ but none in $\{1,2\}\times S'$, or conversely, and define $v_1$ in the same way for the columns; then $u_S+u_{S'}=2u-u_1$. So the term of the pattern is $O(n^e)$ with
\[
 e=u+v-\tfrac12(2u-u_1+2v-v_1)+2=2+\tfrac12(u_1+v_1).
\]
A row which is counted in $u_1$ contains only positions $(i,j)$ with $j\in S\triangle S'$, and there are $2q$ of these; the same is true for the columns. If one of these rows and columns contains only one position, it has degree $1$ in $H_S$ or in $H_{S'}$. Then by Lemma~\ref{lem:bounds}(a) and (b) we gain a factor $n^{-1/2}$, and as $u_1,v_1\le2q$ the term is $O(n^{2+2q-1/2})$. Otherwise $u_1,v_1\le q$ and the term is $O(n^{2+q})$, which is not larger because $q\ge1$.
\end{proof}

\begin{proposition}\label{prop:F}
For fixed $k\ge2$,
\[
 F_k-\E F_k=\sum_{s=2}^k\binom ks(Z_s-\E Z_s)+E_k,\qquad\norm{E_k}_2=O_k(n^{3/4}) .
\]
\end{proposition}
\begin{proof}
In Lemma~\ref{lem:expansion} the sum of the terms with $S=S'$ is $\sum_s\binom ks(1+O(\frac1n))(Z_s-\E Z_s)$, because $Y_{S,S}$ depends only on the size of $S$. By \eqref{eq:Z} the error is $O(1)$ in the norm $\norm\cdot_2$. By Lemma~\ref{lem:mixed} the terms with $S\ne S'$ have norm $O(n^{-q}n^{q+3/4})$.
\end{proof}

Suppose now that $\rho_J\rho_K\to\omega$ along a sequence of pairs of squares. By Proposition~\ref{prop:moments} and \eqref{eq:Z} the moments of the variables $\frac1n(Z_s-\E Z_s)$, $s\ge2$, converge to those of independent centred Gaussian variables $\Gau_s$ with
\begin{equation}\label{eq:varG}
 \Var\Gau_s=s!\,(1+\omega\ind_{s=2}).
\end{equation}
So these variables converge jointly in law, and by Proposition~\ref{prop:F}, jointly for $2\le k\le l$ and with convergence of the covariances,
\begin{equation}\label{eq:limF}
 \frac{F_k-\E F_k}n\Longrightarrow\sum_{s=2}^k\binom ks\Gau_s .
\end{equation}

%% file: sections/06-tails.tex
\section{Large factorial moments}\label{sec:tails}

The number of terms of the sum \eqref{eq:sieve} grows with $n$. To cut it, we need a bound for the fluctuations of $F_k$ which is uniform in $k$ and has the right order $n$. We prove it for all target systems, because we need it again in Section~\ref{sec:rowsymbol}.

\begin{proposition}\label{prop:tails}
There is an absolute constant $C$ with the following property. Let $(\sigma_p)$ be a target system, $V$ a uniformly random permutation, $m_p=\#\{y:V(y)=\sigma_p(y)\}$ and $F_k=\sum_p(m_p)_k$. Then for all $n,k\ge1$
\[
 \Var F_k\le C^kk!\,\Bigl(n^2+\frac1{n^2}\sum_{p\ne q}w_{pq}(w_{pq}-1)\Bigr).
\]
In the setting of Theorem~\ref{thm:main}, $\norm{F_k-\E F_k}_2\le C^k\sqrt{k!}\;n$ for all $n,k\ge1$.
\end{proposition}
\begin{proof}
For integers $m,k\ge0$ we have $(m)_k^2=\sum_j\binom kj^2j!\,(m)_{2k-j}$: classify the pairs of $k$-tuples of different elements of a set with $m$ elements according to their $j$ common elements. Each $m_p$ has the law of the number of fixed points of a uniformly random permutation, so $\E(m_p)_l$ is $1$ for $l\le n$ and $0$ for $l>n$, and
\begin{equation}\label{eq:diag}
 \E(m_p)_k^2\le\sum_j\binom kj^2j!\le4^kk! .
\end{equation}
So $\norm{F_k-\E F_k}_2\le n^22^k\sqrt{k!}$. If $k\ge n^{1/8}$, then $n\le k^8$ and the first assertion follows. For each fixed $n$ it holds if $C$ is large. So we may suppose that $n$ is large and $k<n^{1/8}$. Then $\E(m_p)_k=1$, and
\[
 \Var F_k=\sum_{p,q}\bigl(\E(m_p)_k(m_q)_k-1\bigr).
\]
By \eqref{eq:diag} the terms with $p=q$ contribute at most $4^kk!\,n^2$.

Let $p\ne q$, $\sigma=\sigma_p$, $\tau=\sigma_q$ and $w=w_{pq}$. We count pairs $(E,E')$ of $k$-tuples of columns such that the conditions $V=\sigma$ on $E$ and $V=\tau$ on $E'$ are compatible. Let $j$ be the number of common elements of $E$ and $E'$. These satisfy $\sigma(y)=\tau(y)$, and there are $\binom kj^2j!\,(w)_j$ ways to choose them and their places in the two tuples. The conditions concern $2k-j$ columns, so they hold with probability $1/(n)_{2k-j}$. We often use that $\frac{(M)_l^2}{(M)_{2l}}\le1+\frac{Cl^2}M$ for $l^2\le M$, $M\ge2$.

Let $j=0$. Given $E$, the elements of $E'$ must avoid $E$ and $\tau^{-1}\sigma(E)$. If $z$ is the number of common elements of these two sets, $E'$ can be chosen in $(n-2k+z)_k$ ways. So the contribution of $j=0$ to $\E(m_p)_k(m_q)_k$ is the mean over a uniformly random $k$-tuple $E$ of
\[
 \frac{(n-2k+z)_k}{(n-k)_k}\le\Bigl(1-\frac{k-z}n\Bigr)^k\le1-\frac{k^2}n+\frac{kz}n+\frac{k^4}{n^2} .
\]
The mean of $z$ is $\sum_y\PP(y\in E,\ \tau^{-1}\sigma(y)\in E)\le\frac{wk}n+\frac{k^2}n$. So this contribution is at most $1-\frac{k^2}n+\frac{k^2w}{n^2}+\frac{2k^4}{n^2}$.

For $j=1$ the contribution is at most $k^2w\,\frac{(n-1)_{k-1}^2}{(n)_{2k-1}}\le\frac{k^2w}n\bigl(1+\frac{Ck^2}n\bigr)$. For $j\ge2$ it is at most
\[
 \binom kj^2j!\,(w)_j\,\frac{(n-j)_{k-j}^2}{(n)_{2k-j}}\le C\binom kj^2j!\,\frac{(w)_j}{n^j}\le C\binom kj^2j!\,\frac{w(w-1)}{n^2} ,
\]
because $w\le n$. Altogether
\[
 \E(m_p)_k(m_q)_k-1\le\frac{k^2(w_{pq}-1)}n+\frac{Ck^4(1+w_{pq})}{n^2}+C4^kk!\,\frac{w_{pq}(w_{pq}-1)}{n^2} .
\]
We sum over $p\ne q$. By \eqref{eq:sumw}, $\sum_{p\ne q}(w_{pq}-1)=(n^4-n^3)-(n^4-n^2)\le0$ and $\sum_{p\ne q}(1+w_{pq})\le2n^4$. This proves the first assertion.

In the setting of Theorem~\ref{thm:main} the targets depend on $U$. As $\E[F_k|U]$ does not depend on $U$, we have $\Var F_k=\E\Var(F_k|U)$. The second assertion follows from the first one, applied for each $U$, and from Lemma~\ref{lem:H}, since $\rho_J\rho_K\le1$.
\end{proof}

%% file: sections/07-proofs.tex
\section{Proofs of the theorems}\label{sec:proofs}

\emph{Proof of Theorem~\ref{thm:joint}.} For integers $m,j\ge0$ we have $\ind_{m=j}=\sum_{k\ge j}(-1)^{k-j}\binom kj\frac{(m)_k}{k!}$, hence
\begin{equation}\label{eq:N}
 N_j=\sum_{k\ge j}(-1)^{k-j}\binom kj\frac{F_k}{k!} .
\end{equation}
Let $N_j^{(M)}$ be the sum of the terms with $k\le M$. As $\binom kj\le2^k$, Proposition~\ref{prop:tails} gives
\[
 \frac1n\bigl\lVert(N_j-\E N_j)-(N_j^{(M)}-\E N_j^{(M)})\bigr\rVert_2\le\sum_{k>M}\frac{(2C)^k}{\sqrt{k!}}=:\delta_M ,
\]
where $\delta_M\to0$ as $M\to\infty$, uniformly in $n$, $J$, $K$. For fixed $M$ and $\rho_J\rho_K\to\omega$, by \eqref{eq:limF} the variables $\frac1n(N_j^{(M)}-\E N_j^{(M)})$ converge jointly in law, with their covariances, to
\[
 \sum_{s=2}^Mc_{j,s}^{(M)}\Gau_s,\qquad c_{j,s}^{(M)}=\sum_{k=\max(j,s)}^M(-1)^{k-j}\binom kj\binom ks\frac1{k!} .
\]
Here $\binom kj\le2^k$ and $\binom ks\frac1{k!}=\frac1{s!\,(k-s)!}$, so the sum over $k$ converges absolutely as $M\to\infty$. We define $c_{j,s}$ by the infinite series, for all $s\ge0$; then $|c^{(M)}_{j,s}|$ and $|c_{j,s}|$ are at most $\e^22^s/s!$. So the sums converge in $L^2$ to $\sum_{s\ge2}c_{j,s}\Gau_s$. By the uniform bound $\delta_M$, the variables $\frac1n(N_j-\E N_j)$ converge jointly in law to these limits, with their covariances.

It remains to compute the covariances. Let $\nu$ be a Poisson variable of mean one, so that $\E(\nu)_k=1$ for all $k$, and let
\[
 \chi_s(m)=\sum_{l=0}^s(-1)^{s-l}\binom sl(m)_l
\]
be the Charlier polynomials. Their generating function $\sum_s\chi_s(m)t^s/s!$ is $\e^{-t}(1+t)^m$, so $\sum_{s,s'}\E[\chi_s(\nu)\chi_{s'}(\nu)]\frac{t^su^{s'}}{s!\,s'!}=\e^{-t-u}\,\e^{(1+t)(1+u)-1}=\e^{tu}$; thus they are orthogonal, with $\E\chi_s(\nu)^2=s!$. By inversion $(m)_k=\sum_s\binom ks\chi_s(m)$. As in \eqref{eq:diag} we have $\norm{(\nu)_k}_2\le2^k\sqrt{k!}$, so the series $\ind_{\nu=j}=\sum_k(-1)^{k-j}\binom kj\frac{(\nu)_k}{k!}$ converges absolutely in $L^2$. Taking the scalar product with $\chi_s(\nu)$ term by term, we get $\E[\ind_{\nu=j}\chi_s(\nu)]=s!\,c_{j,s}$, that is $c_{j,s}=p_j\chi_s(j)/s!$. The closure of the space spanned by the polynomials $\chi_s(\nu)$ contains $\ind_{\nu=j}$, so
\[
 \sum_{s\ge0}s!\,c_{i,s}c_{j,s}=\E\ind_{\nu=i}\ind_{\nu=j}=p_i\ind_{i=j} .
\]
By \eqref{eq:varG} the limit covariance is
\[
 \sum_{s\ge2}s!\,(1+\omega\ind_{s=2})\,c_{i,s}c_{j,s}=p_i\ind_{i=j}-p_ip_j\chi_0(i)\chi_0(j)-p_ip_j\chi_1(i)\chi_1(j)+\frac\omega2p_ip_j\chi_2(i)\chi_2(j).
\]
As $\chi_0=1$, $\chi_1(m)=m-1$ and $\chi_2(m)=m^2-3m+1$, this is $\Gamma_{ij}$.\qed

\smallskip
\emph{Proof of the limit law in Theorem~\ref{thm:main}.} We have $R=n^2-N_0$. For $i=j=0$ Theorem~\ref{thm:joint} gives $\Gamma_{00}=\e^{-1}-\e^{-2}(1+1-\frac\omega2)$, which is the limit of $n^{-2}\Var R$ found in Section~\ref{sec:variance}. It is at least $\e^{-1}-2\e^{-2}>0$. If the limit law were not uniform, it would fail along a sequence of pairs of squares whose orders tend to infinity. As $0\le\rho_J\rho_K\le1$, we could suppose that $\rho_J\rho_K$ converges, against Theorem~\ref{thm:joint}. (Convergence in law to a continuous law implies uniform convergence of the distribution functions.)\qed

\smallskip
\emph{Proof of Corollary~\ref{cor:random}.} Let $K$ be uniformly random. Its law does not change if its rows and its columns are permuted. So $r(J,K)$ has the law of the variable $R$ which is obtained from $J$, $K$ and two permutations independent of $K$. Given $K$, the mean of $R$ is $n^2(1-D_n/n!)$, which does not depend on $K$. So by Theorem~\ref{thm:main}
\[
 \Var r(J,K)=n^2\Bigl(\e^{-1}-2\e^{-2}+\frac{\rho_J\,\E\rho_K}{2\e^2}\Bigr)+O(n).
\]
Kwan and Sudakov \cite[Theorem~1]{KS} proved that $\E I_K\le(\frac12+o(1))n^2$; in fact $\E I_K=(\frac14+o(1))n^2$ \cite[Theorem~1.4]{KKMP}. So $\E\rho_K=O(\frac1n)$, and $\rho_K\to0$ in probability. By Theorem~\ref{thm:main} the conditional distribution function of $(R-\E R)/n$ given $K$ is uniformly close to that of the normal law of variance $\e^{-1}-2\e^{-2}+\frac{\rho_J\rho_K}{2\e^2}$. Take the mean over $K$. Finally $|\E R-(1-\e^{-1})n^2|\le n^2/(n+1)!$.\qed

%% file: sections/08-conjugates.tex
\section{A square and its conjugates: arbitrary squares}\label{sec:conj}

\subsection{Relabelling}
Regard $L$ as the set of the triples (row, column, symbol). Let $\alpha$, $\beta$, $\gamma$ be independent uniformly random permutations of $\{1,\dots,n\}$, and let $L'=\{(\alpha x,\beta y,\gamma z):(x,y,z)\in L\}$. This is the random relabelling of Section~\ref{ss:conjresults}. The pair $(a,b)$ is contained in the cell $(s,t)$ of the superposition of $L'$ and a conjugate if $(s,t,a)\in L'$ and if a second triple, formed by $s$, $t$ and $b$, is in $L'$. The second triple is
\begin{equation}\label{eq:five}
 (t,s,b),\qquad (b,s,t)\ \text{ or }\ (t,b,s),\qquad (b,t,s)\ \text{ or }\ (s,b,t)
\end{equation}
for the transpose, for the two conjugates given by the cyclic permutations of the three coordinates, and for the two conjugates in which the symbols are exchanged with the rows or with the columns.

\medskip
\emph{Proof of Theorem~\ref{thm:conj}(a).} Let the second triple be $(b,s,t)$. Put $x=\alpha^{-1}s$ and $y=\beta^{-1}t$. The conditions are
\[
 L(x,y)=\gamma^{-1}a\qquad\text{and}\qquad(\alpha^{-1}b,\ Ux,\ Vy)\in L,\qquad U=\beta^{-1}\alpha,\quad V=\gamma^{-1}\beta .
\]
Let $K$ be the Latin square such that $K(x',y')$ is the row of $L$ which contains the symbol $y'$ in the column $x'$. It is a conjugate of $L$, and the second condition is $K(Ux,Vy)=\alpha^{-1}b$. The permutations $U$ and $V$ are uniformly random and independent, and the names of the symbols do not matter. So the number of different pairs has the law of $R$ for the squares $J=L$ and $K$. A conjugate of $L$ has the same number of intercalates as $L$, so $\rho_K=\rho_L$. If the second triple is $(t,b,s)$, the argument is the same with $U=\gamma^{-1}\alpha$, $V=\alpha^{-1}\beta$, and $K(x',y')$ is the column of $L$ which contains the symbol $x'$ in the row $y'$.\qed

\subsection{The transpose}
The rest of this section is the proof of Theorem~\ref{thm:conj}(b). Now only one random permutation remains. With $s=\alpha u$, $t=\alpha v$ and $\Theta=\beta^{-1}\alpha$, and after renaming the symbols, the multiplicity of $(a,b)$ is
\[
 m_{ab}=\#\{(u,v):L(u,\Theta v)=a,\ L(v,\Theta u)=b\},
\]
where $\Theta$ is a uniformly random permutation. Let $N_0$ be the number of pairs $(a,b)$ with $m_{ab}=0$, so that $r(L',L'^{\mathsf T})=n^2-N_0$. Let $P_a$ be the permutation, from rows to columns, with $L(u,P_au)=a$. A \emph{hit} of $(a,b)$ is a cell $(u,v)$ with
\[
 \Theta v=P_au,\qquad\Theta u=P_bv .
\]
A cell is a hit of exactly one pair, and every $u$ is in at most two hits of a given pair $(a,b)$, once as the first and once as the second coordinate. If $a\ne b$, then $P_b^{-1}P_a$ has no fixed point, and there is no hit $(u,u)$. The numbers $m_{ab}$ no longer have exactly the law of the number of fixed points of a random permutation. We need two estimates for them, also if a few values of $\Theta$ are known.

Let $Q$ be a set of at most $\ell$ rows, and suppose that the values of $\Theta$ on $Q$ are given. Let $X^Q_{ab}$ be the number of hits $(u,v)$ of $(a,b)$ with $u,v\notin Q$; so $X^Q_{ab}\le m_{ab}\le X_{ab}^Q+2\ell$. The next two lemmas concern the conditional law given $\Theta|_Q$, with constants which do not depend on $Q$, on the given values and on $L$. Let $\nu$ be a Poisson variable of mean one.

\begin{lemma}\label{lem:crude}
For every $B\ge1$ there is $C_B$ such that $\E[B^{X^Q_{ab}}\,|\,\Theta|_Q]\le C_B$ for all $n$, $a$, $b$, $Q$.
\end{lemma}
\begin{proof}
Let $E_l$ be the number of $l$-tuples of hits $(u_j,v_j)$ outside $Q$ such that the sets $\{u_j,v_j\}$ are disjoint. A tuple of cells, $i$ of them with $u_j=v_j$, contains $2l-i$ different rows. So with $M=n-|Q|$ there are at most $\binom li(M)_{2l-i}$ such tuples, and each consists of hits with probability at most $1/(M)_{2l-i}$. Hence $\E E_l\le2^l$. A hit meets at most two other ones, so $X^Q_{ab}\ge3l$ implies $E_l\ge\prod_{i<l}(3l-3i)=3^ll!$, and $\PP(X^Q_{ab}\ge3l)\le(2/3)^l/l!$.
\end{proof}

\begin{lemma}\label{lem:poisson}
Let $a\ne b$, let $n$ be large in terms of $\ell$, and $1\le k\le n^{1/8}$. Then $\E[(X^Q_{ab})_k\,|\,\Theta|_Q]=1+O_\ell(k^2/n)$. If $Q=\varnothing$, then $\E(m_{ab})_k=1-\frac kn+O(\frac{k^8}{n^2})$. Consequently, if $|\varphi(m)|\le\eps B^m$ for all $m$,
\[
 \E[\varphi(X^Q_{ab})\,|\,\Theta|_Q]=\E\varphi(\nu)+O_{\ell,B}(\eps/n),\qquad\text{and}\qquad\PP(m_{ab}=0)=\e^{-1}\Bigl(1+\frac1n\Bigr)+O(n^{-2}).
\]
\end{lemma}
\begin{proof}
We count $k$-tuples of different hits $(u_j,v_j)$. The $u_j$ are different, and so are the $v_j$. Let $t$ be the number of coincidences $u_j=v_l$. Then the tuple contains $2k-t$ rows, and it consists of hits with probability at most $1/(n-|Q|)_{2k-t}\le2n^{-(2k-t)}$.

\emph{Tuples without coincidence.} The rows must avoid $Q$, their prescribed images $P_au_j$, $P_bv_j$ must avoid the given values, and we need $P_au_j\ne P_bv_l$ for all $j,l$. So the number of tuples is between $(n-4k-3\ell)^{2k}$ and $(n-|Q|)_{2k}$, and the contribution is $1+O_\ell(k^2/n)$. If $Q=\varnothing$, it is the probability that $2k$ different random rows satisfy $v_l\ne P_b^{-1}P_au_j$ for all $j,l$. Each of the $k^2$ forbidden equalities has probability $\frac1{n-1}$, because $P_b^{-1}P_a$ has no fixed point. Two of them hold together with probability $O(n^{-2})$, and never if they have the same $j$ or the same $l$. So the contribution is $1-\frac{k^2}n+O(\frac{k^4}{n^2})$.

\emph{Tuples with coincidences.} If $u_j=v_l$, then $P_bv_j=\Theta u_j=\Theta v_l=P_au_l$, that is
\[
 (u_j,v_j)=(v_l,\,P_b^{-1}P_au_l).
\]
The coincidences form a partial injection $l\to j$, so there are at most $\binom kt^2t!\le k^{2t}$ patterns with $t$ coincidences. Consider the components of the pattern. A path of $g$ hits is determined by its first hit and contains $g+1$ rows; so it gives a factor $n^{2-(g+1)}$, that is $n^{-1}$ for each arrow. A cycle of $g$ hits contains $g$ rows. The cases $g=1,2$ are impossible, because $P_b^{-1}P_a$ has no fixed point. For $g=3$ we get $u=P_b^{-1}P_av$ for the first hit $(u,v)$, so there are at most $n$ choices and the factor is $n^{-2}$. For $g\ge4$ the factor is at most $n^{2-g}\le n^{-g/2}$. So a pattern contributes at most $2n^{-t}$ for $t\le2$ and at most $2\min(n^{-2},n^{-t/2})$ for $t\ge3$. For $k\le n^{1/8}$ the patterns with $t\ge1$ contribute $O(k^2/n)$, and those with $t\ge2$ contribute $O(k^8/n^2)$. If $t=1$ and $Q=\varnothing$ there are $k(k-1)$ patterns, and each contributes
\[
 \frac{n(n-2)(n-3)_{2k-4}}{(n)_{2k-1}}\Bigl(1+O\Bigl(\frac{k^2}n\Bigr)\Bigr)=\frac1n+O\Bigl(\frac{k^2}{n^2}\Bigr).
\]
The sum of the main terms is $1-\frac{k^2}n+\frac{k(k-1)}n=1-\frac kn$.

\emph{Consequences.} We have $\varphi(m)=\sum_k\Delta^k\varphi(0)\binom mk$ with $|\Delta^k\varphi(0)|\le\eps(1+B)^k$, where $\Delta$ is the difference operator. The terms with $k>k_0=\lfloor n^{1/8}\rfloor$ add up to at most $\eps2^{-k_0}(3+2B)^m$, which is negligible by Lemma~\ref{lem:crude}, and similarly for $\nu$. For $\varphi(m)=\ind_{m=0}$ we have $\Delta^k\varphi(0)=(-1)^k$, and $\sum_k\frac{(-1)^k}{k!}(1-\frac kn)=\e^{-1}(1+\frac1n)$.
\end{proof}

\emph{The mean.} If $a=b$, a hit is a cell $(u,v)$ with $v=Su$ and $u=Sv$, where $S=\Theta^{-1}P_a$ is a uniformly random permutation. So $m_{aa}=0$ if and only if $S$ has no cycle of length $1$ or $2$. The probability of this event is the sum of the coefficients of $\e^{-z-z^2/2}$ up to degree $n$, hence $\e^{-3/2}+O(\frac1n)$. With Lemma~\ref{lem:poisson},
\[
 \E N_0=n(n-1)\e^{-1}\Bigl(1+\frac1n\Bigr)+O(1)+n\e^{-3/2}+O(1)=\e^{-1}n^2+\e^{-3/2}n+O(1).
\]
This is the first assertion of Theorem~\ref{thm:conj}(b).

\subsection{A bound for the fluctuations of all functions of the multiplicities}
For two independent permutations we have controlled the large factorial moments in Section~\ref{sec:tails}, where the exact values of the means were essential. Here we use a different argument, with second differences. For a function $f$ of a bijection $\Theta$ and a transposition $s$ of its domain let $\Delta_sf(\Theta)=f(\Theta\circ s)-f(\Theta)$.

\begin{lemma}\label{lem:poincare}
Let $\Theta$ be a uniformly random bijection between two sets with $m$ elements. Then $\Var f(\Theta)\le\frac1m\sum_s\E(\Delta_sf)^2$, where $s$ runs over the transpositions.
\end{lemma}
\begin{proof}
Induction on $m$. Let $y$ be in the domain. Then $\Var f=\E\Var(f|\Theta(y))+\Var g(\Theta(y))$, where $g(z)=\E[f\,|\,\Theta(y)=z]$. By induction the first term is at most $\frac1{m-1}\sum_{s\not\ni y}\E(\Delta_sf)^2$. If $\Theta$ is uniformly random with $\Theta(y)=z$ and $\Theta(y')=z'$, then $\Theta\circ(y\,y')$ is uniformly random with $\Theta(y)=z'$. So $(g(z)-g(z'))^2\le\E[(\Delta_{(y\,y')}f)^2\,|\,\Theta(y)=z]$ with $y'=\Theta^{-1}(z')$, and
\[
 \Var g(\Theta(y))=\frac1{2m^2}\sum_{z\ne z'}(g(z)-g(z'))^2\le\frac1{2m}\sum_{y'\ne y}\E(\Delta_{(y\,y')}f)^2 .
\]
Take the mean over $y$. The coefficient of each transposition is at most $\frac{m-2}{m(m-1)}+\frac1{m^2}\le\frac1m$.
\end{proof}

\begin{proposition}\label{prop:allfunctions}
Let $|\varphi(m)|\le\eps4^m$ for all $m\ge0$, and $G=\sum_{a,b}\varphi(m_{ab})$. Then $\Var G\le C\eps^2n^2$, where $C$ does not depend on $n$, $L$, $\varphi$ and $\eps$.
\end{proposition}
\begin{proof}
We may suppose that $n$ is large. Let $s=(y_1\,y_2)$ and $D=\Delta_sG$. Fix the values $\Theta y_1=z_1$, $\Theta y_2=z_2$. We shall show that
\begin{equation}\label{eq:twobounds}
 \bigl|\E[D\,|\,z_1,z_2]\bigr|\le C\eps,\qquad\E\bigl[(\Delta_{s'}D)^2\,\big|\,z_1,z_2\bigr]\le C\eps^2\ \text{ for each $s'$ disjoint from $s$.}
\end{equation}
Then Lemma~\ref{lem:poincare}, applied to $\Theta$ outside $\{y_1,y_2\}$, gives $\Var(D|z_1,z_2)\le C\eps^2n$. So $\E D^2\le C\eps^2n$ for each of the $\binom n2$ transpositions $s$, and Lemma~\ref{lem:poincare} for $G$ gives the proposition.

\emph{First bound.} Let $X_{ab}$ be the number of hits which avoid $y_1$ and $y_2$; it is the same for $\Theta$ and $\Theta\circ s$. Let $\zeta_{ab}\le4$ be the number of the other hits. Put
\[
 T(z_1,z_2)=\E\Bigl[\sum_{a,b}\bigl(\varphi(X_{ab}+\zeta_{ab})-\varphi(X_{ab})\bigr)\,\Big|\,z_1,z_2\Bigr].
\]
The law of $\Theta\circ s$ given $(z_1,z_2)$ is the law of $\Theta$ given $(z_2,z_1)$. So $\E[D|z_1,z_2]=T(z_2,z_1)-T(z_1,z_2)$, and it suffices to show that, with $\varphi'(m)=\varphi(m+1)-\varphi(m)$,
\begin{equation}\label{eq:T}
 T(z_1,z_2)=4(n-2)\,\E\varphi'(\nu)+O(\eps).
\end{equation}
We have $\varphi(X+\zeta)-\varphi(X)=\zeta\varphi'(X)+O(\eps4^X\ind_{\zeta\ge2})$ for $\zeta\le4$.

The error terms are bounded by $C\eps$ times the sum of $4^{X_{ab}}$ over the pairs of different cells which meet $\{y_1,y_2\}$ and are hits of the same pair $(a,b)$. Fix also the values of $\Theta$ at the rows contained in these cells. By Lemma~\ref{lem:crude} it suffices to show that the mean number of such pairs of cells is $O(1)$. If both coordinates of one of the cells are in $\{y_1,y_2\}$, then $(a,b)$ is fixed and determines the second cell up to $O(1)$ possibilities. If the cells are $(u,y_i)$ and $(u',y_{i'})$, then $L(u,z_i)=L(u',z_{i'})$. For $i=i'$ this gives $u=u'$. For $i\ne i'$ it determines $u'\ne u$ by $u$, and $L(y_i,\Theta u)=L(y_{i'},\Theta u')$ determines $\Theta u'$ by $\Theta u$, which has probability $O(\frac1n)$; the sum over $u$ is $O(1)$. The case of $(y_i,u)$ and $(y_{i'},u')$ is symmetric. If the cells are $(u,y_i)$ and $(y_{i'},u')$, then $L(u,z_i)=L(y_{i'},\Theta u')$ and $L(y_i,\Theta u)=L(u',z_{i'})$. These conditions determine $\Theta u$ and $\Theta u'$. They have probability $O(n^{-2})$ if $u\ne u'$ and $O(n^{-1})$ if $u=u'$, and the sum is $O(1)$.

There remains the sum of $\varphi'(X_{ab})$ over the cells which meet $\{y_1,y_2\}$, where $(a,b)$ is the pair of which the cell is a hit. The four cells with both coordinates in $\{y_1,y_2\}$ contribute $O(\eps)$. Consider a cell $(u,y_i)$ with $u\notin\{y_1,y_2\}$; the cells $(y_i,u)$ are treated in the same way, with $a$ and $b$ exchanged. Fix also $\Theta u=z$. Then $a=L(u,z_i)$ and $b=L(y_i,z)$. A hit of $(a,b)$ which avoids $y_1,y_2$ and contains $u$ cannot be $(u,t)$, because this would imply $\Theta t=z_i=\Theta y_i$. If it is $(t,u)$, then $L(t,z)=a$ and $L(u,\Theta t)=b$; so $t$ and $\Theta t$ are determined, and this has probability $O(\frac1n)$. Hence by Lemma~\ref{lem:crude} we may replace $X_{ab}$ by $X^Q_{ab}$, with $Q=\{y_1,y_2,u\}$, up to an error $O(\eps/n)$ in the mean. The equality $a=b$ holds for at most one value of $z$, which has probability $O(\frac1n)$. For all the other values, Lemma~\ref{lem:poisson} gives $\E\varphi'(\nu)+O(\eps/n)$. The sum over the $4(n-2)$ cells is \eqref{eq:T}.

\emph{Second bound.} Let $s'=(y_3\,y_4)$ and $Y=\{y_1,y_2,y_3,y_4\}$. Fix all the values $\Theta y_i=z_i$. The four bijections $\Theta$, $\Theta s=\Theta\circ s$, $\Theta s'$, $\Theta ss'$ agree outside $Y$. We have $\Delta_{s'}D=\sum_{a,b}\delta_{ab}$, where $\delta_{ab}$ is the second difference of $\varphi(m_{ab})$. If $(a,b)$ has no hit which meets $\{y_1,y_2\}$ for any of the four bijections, then $m_{ab}$ is the same for $\Theta$ and $\Theta s$, and for $\Theta s'$ and $\Theta ss'$, so $\delta_{ab}=0$. The same is true for $\{y_3,y_4\}$. So if $\delta_{ab}\ne0$ there are two of the four bijections, $\omega$ and $\omega'$, a hit $c$ for $\omega$ which meets $\{y_1,y_2\}$ and a hit $c'$ for $\omega'$ which meets $\{y_3,y_4\}$, both for the pair $(a,b)$. Let $\mathcal J$ be the set of the quadruples $(\omega,\omega',c,c')$ such that $c$ and $c'$ are hits of the same pair in this sense. If $X_{ab}$ is now the number of hits which avoid $Y$, the multiplicity is at most $X_{ab}+8$ for all four bijections. So $|\Delta_{s'}D|\le C\eps\sum_{\mathcal J}4^{X_{ab}}$. We expand the square of this sum, use $4^X4^{X'}\le16^X+16^{X'}$, fix $\Theta$ at the at most $8$ rows concerned, and apply Lemma~\ref{lem:crude}. The result is
\[
 \E[(\Delta_{s'}D)^2\,|\,\Theta|_Y]\le C\eps^2\,\E\bigl[|\mathcal J|^2\,\big|\,\Theta|_Y\bigr].
\]
We show that the last expectation is bounded. If both coordinates of $c$ or of $c'$ are in $Y$, this cell determines $(a,b)$ and hence the other one, up to $O(1)$ possibilities. For the other elements of $\mathcal J$ we fix $\omega$, $\omega'$ and the types of the cells; it suffices to bound the second moment of the number $\mathcal J_0$ of the elements of each type.

(i) Let $c=(u,y_i)$ and $c'=(u',y_{i'})$ with $i\le2<i'$. As $\omega y_i\in\{z_1,z_2\}$ and $\omega'y_{i'}\in\{z_3,z_4\}$ are different, $u'=\pi u$ for a permutation $\pi$ without fixed point; and $\Theta u'=\kappa\Theta u$, where $\kappa$ has no fixed point since $y_i\ne y_{i'}$. For given $u$ this has probability $O(\frac1n)$, so $\E\mathcal J_0=O(1)$. In $\E\mathcal J_0^2$, the pairs $(u,\tilde u)$ with disjoint sets $\{u,\pi u\}$, $\{\tilde u,\pi\tilde u\}$ contribute at most $n^2\cdot n^2/(n-4)_4$, and the other ones at most $3\,\E\mathcal J_0$.

(ii) Let $c=(u,y_i)$ and $c'=(y_{i'},u')$. Then $\Theta u'$ is a given bijective function of $u$, and $\Theta u$ one of $u'$. So for a given $\Theta$ each of $u$, $u'$ determines the other one. Two elements with disjoint sets $\{u,u'\}$ contain together $h$ rows, for which there are at most $n^h$ choices, each with probability at most $1/(n-4)_h$. For a given element there are at most four others which meet it. So $\E\mathcal J_0^2=O(1)$.

The other two types are symmetric to these.
\end{proof}

\subsection{Moments}
We use the centred functions $h_a$ of Section~\ref{sec:expansion} for the square $J=L$. For finite sets $S,S'$ let now
\[
 Y_{S,S'}=\sum\ \sum_a\prod_{j\in S}h_a(u_j,\Theta v_j)\ \sum_b\prod_{j\in S'}h_b(v_j,\Theta u_j),\qquad Z_k=Y_{\{1,\dots,k\},\{1,\dots,k\}},
\]
where the first sum is over the families $(u_j,v_j)_{j\in S\cup S'}$ in $\Lists_{S\cup S'}$. Then Lemma~\ref{lem:expansion} is true for $F_k=\sum_{a,b}(m_{ab})_k$ with these variables, and with the same proof: if $S$ is empty, $Y_{S,S'}$ is not random, because $(u_j,v_j)\mapsto(v_j,\Theta u_j)$ is a bijection of $\Lists_{S'}$.

We expand a product of variables $Y_{S_i,S'_i}$, $1\le i\le r$. A position is now a pair $p=(i,j)$ with $j\in S_i\cup S_i'$, and it has two \emph{points} $u_p$ and $v_p$, whose values are rows. Group the terms according to the partition of all points by equality. Let there be $m$ classes. As $\Theta$ maps $m$ different rows to $m$ uniformly random different columns, we get
\begin{equation}\label{eq:onesquare}
 \E\prod_iY_{S_i,S_i'}=\sum\frac{A^*}{(n)_m},
\end{equation}
where the sum is over the partitions, and $A^*$ is the sum, over all injective maps $x$ and $y$ from the set of the classes to $\{1,\dots,n\}$, and over symbols $a_i$, $b_i$, of
\[
 \prod_i\ \prod_{j\in S_i}h_{a_i}\bigl(x[u_p],y[v_p]\bigr)\prod_{j\in S_i'}h_{b_i}\bigl(x[v_p],y[u_p]\bigr),\qquad p=(i,j).
\]
Here $[\cdot]$ denotes the class of a point. So $A^*$ is a sum $A(H)$ as in Section~\ref{sec:conf}, for the \emph{single} square $L$: each class serves as a row and as a column of $H$, and there are $2r$ lists, $\alpha_i$ with the positions $([u_p],[v_p])$ and $\beta_i$ with the positions $([v_p],[u_p])$. Condition \eqref{eq:matching} is satisfied. If $S_i\ne S_i'$, some classes may serve only as a row or only as a column; the other value is then free.

\begin{proposition}\label{prop:momentsT}
Let $k_1,\dots,k_r\ge2$ be fixed, and let $\operatorname{inv}(k)$ be the number of permutations $\tau$ of $\{1,\dots,k\}$ with $\tau^2=1$. Then
\[
 \E\prod_{i=1}^r\frac{Z_{k_i}}n=\sum_\pi\ \prod_{\{i,i'\}\in\pi}2\,k_i!\,\bigl(1+\rho_L^2\ind_{k_i=2}\bigr)\prod_{\{i\}\in\pi}\operatorname{inv}(k_i)+O(n^{-1/2}),
\]
where $\pi$ runs over the partitions of $\{1,\dots,r\}$ into pairs $\{i,i'\}$ with $k_i=k_{i'}$ and sets with one element.
\end{proposition}
\begin{proof}
Now $H$ has $N_H=2m+2r$ vertices, so $n^r(n)_m=n^{N_H/2}(1+O(\frac1n))$. As in the proof of Proposition~\ref{prop:moments}, the term of $H$ in \eqref{eq:onesquare}, divided by $n^r$, is $n^{-N_H/2}A_0(H)+O(n^{-1/2})$, and it is $O(n^{-1/2})$ unless all components of $H$ are special. The exchange of the two roles of each class, together with the exchange of $\alpha_i$ and $\beta_i$, is a symmetry of $H$. It permutes the components and preserves their types (i) and (ii).

\emph{A component with the lists $\alpha_i$ and $\beta_i$.} In type (i) there is a permutation $\tau$ of the positions with $v_j\sim u_{\tau j}$ and $u_j\sim v_{\tau j}$ for all $j$, where $\sim$ is the equivalence of points. Then $u_j\sim u_{\tau^2j}$, and $\tau^2=1$ because the $u_j$ are different. Conversely each $\tau$ with $\tau^2=1$ defines a partition, with $m=k_i$ classes. By Lemma~\ref{lem:values}, $A_0=n^{k_i+1}(1+O(\frac1n))$, and the component contributes the factor $1$. Type (ii) is impossible: the first position $([v_1],[u_1])$ of $\beta_i$ would be equal to $([u_1],[v_2])$ or to $([u_2],[v_1])$, hence $v_1\sim v_2$ or $u_1\sim u_2$.

\emph{Other components.} A component with the lists $\alpha_i,\alpha_{i'}$, where $i\ne i'$, comes with its image, which has the lists $\beta_i,\beta_{i'}$; and a component with the lists $\alpha_i,\beta_{i'}$ comes with the lists $\beta_i,\alpha_{i'}$. A class which would be a row and also a column of one of the two components would be in both, so there are $2k$ classes if $k=k_i=k_{i'}$. In type (i) there are $k!$ identifications of the positions, and the two values multiply to $n^{2(k+1)}(1+O(\frac1n))$. In type (ii), where $k=2$, there are two ways to order the second diagonal, and the values multiply to $(\rho_Ln^3)^2$. After division by $n^{2k+2}$ we get $k!$ and $2\rho_L^2$. The two possible pairings of the four lists give the factor $2$.
\end{proof}

If $S\ne S'$ have at least two elements and $q=|S\triangle S'|$, then
\begin{equation}\label{eq:mixedT}
 \norm{Y_{S,S'}}_2=O(n^{q+3/4}).
\end{equation}
This is proved like Lemma~\ref{lem:mixed}. In \eqref{eq:onesquare} with $r=2$ let $m_1$ be the number of the classes which serve only as a row or only as a column. There are four lists, so $H$ has $2m-m_1+4$ vertices, there are at most $n^{m_1}$ choices for the free values, and the term is $O(n^{2+m_1/2})$. These $m_1$ classes contain only points of positions $(i,j)$ with $j\in S\triangle S'$, and there are $4q$ such points. If one of the classes contains only one point, it is a row or a column of degree $1$; we gain a factor $n^{-1/2}$, and the term is $O(n^{2+2q-1/2})$. Otherwise $m_1\le2q$, and the term is $O(n^{2+q})$.

\subsection{End of the proof}
By \eqref{eq:mixedT}, Proposition~\ref{prop:F} is true here with the same proof: $F_k-\E F_k=\sum_{s=2}^k\binom ks(Z_s-\E Z_s)+E_k$ with $\norm{E_k}_2=O_k(n^{3/4})$. Consider a sequence of squares $L$ such that $\rho_L^2\to\omega$. By Proposition~\ref{prop:momentsT} the variables $\frac1n(Z_s-\E Z_s)$ converge jointly in law, with their moments, to independent centred Gaussian variables $\Gau_s$ of variance $2\,s!\,(1+\omega\ind_{s=2})$.

For $M\ge1$ we have $\ind_{m=0}=\sum_{k\le M}\frac{(-1)^k}{k!}(m)_k+\psi_M(m)$ with
\[
 |\psi_M(m)|\le\sum_{k>M}\binom mk\le2^m\ind_{m>M}\le2^{-M}4^m .
\]
By Proposition~\ref{prop:allfunctions}, $N_0-\E N_0$ differs from $\sum_{k\le M}\frac{(-1)^k}{k!}(F_k-\E F_k)$ by a variable of norm at most $C2^{-M}n$, uniformly in $L$. Let $n\to\infty$ and then $M\to\infty$. As in Section~\ref{sec:proofs}, $\frac1n(N_0-\E N_0)$ converges in law, with its variance, to
\[
 \sum_{s\ge2}c_s\Gau_s,\qquad c_s=\sum_{k\ge s}\frac{(-1)^k}{k!}\binom ks=\frac{(-1)^s}{\e\,s!},
\]
whose variance is $2\e^{-2}\sum_{s\ge2}\frac1{s!}+\omega\e^{-2}=2(\e^{-1}-2\e^{-2})+\omega\e^{-2}$. The uniformity in $L$ follows as in the proof of Theorem~\ref{thm:main}.\qed

\begin{remark}
Proposition~\ref{prop:momentsT} explains the shift of the mean in another way. The limits of the means of $\frac1nZ_s$ contribute $\sum_{s\ge2}c_s\operatorname{inv}(s)=\e^{-1}\sum_{s\ge0}\frac{(-1)^s}{s!}\operatorname{inv}(s)=\e^{-1}\e^{-1+1/2}=\e^{-3/2}$ to the limit of $\frac1n(\E N_0-\e^{-1}n^2)$; the terms $s=0$ and $s=1$ cancel each other.
\end{remark}

%% file: sections/09-rowsymbol.tex
\section{Exchanging the symbols with the rows}\label{sec:rowsymbol}

In this section we prove Theorem~\ref{thm:rowsymbol}. If $M=L^{\mathsf T}$, the pairs which appear in the superposition of $L$ and of its conjugate with columns and symbols exchanged are those of $M$ and of its conjugate with rows and symbols exchanged. So we consider only the second one.

\subsection{Targets, and abelian groups}
By \eqref{eq:five} the pair $(a,b)$ is contained in the cell $(s,t)$ if $(s,t,a)$ and $(b,t,s)$ are in $L'$. Put $x=\alpha^{-1}s$ and $V=\gamma^{-1}\alpha$, and rename the symbols $a$ and the rows $b$. For a symbol $a$ and a row $b$ of $L$ define
\[
 \sigma_{ab}(x)=L(b,y),\qquad\text{where $y$ is the column with }L(x,y)=a .
\]
Then the multiplicity of the pair $(a,b)$ is $m_{ab}=\#\{x:V(x)=\sigma_{ab}(x)\}$, where $V$ is a uniformly random permutation. For a given row $x$ and a given symbol $z$ there is, for each $a$, exactly one $b$ with $\sigma_{ab}(x)=z$, and also for each $b$ exactly one $a$. So the permutations $\sigma_{ab}$, $p=(a,b)$, form a target system in the sense of Section~\ref{ss:targets}. But there is no second random permutation. The multiplicities are numbers of fixed points of random permutations, so the mean of $N_0=n^2-r$ is $n^2D_n/n!$ for every $L$. This proves part (a) of the theorem.

Let $L$ be the addition table of an abelian group $\Lambda$ of order $n$. Then $\sigma_{ab}(x)=a+b-x$ depends only on $a+b$, and $N_0=n\mathsf M$, where $\mathsf M$ is the number of elements of $\Lambda$ which are not of the form $x+V(x)$. Two different targets $x\mapsto c-x$ agree nowhere. So by Lemma~\ref{lem:two} with $w=0$
\[
 \Var\mathsf M=n(\e^{-1}-\e^{-2})+n(n-1)\,\e^{-2}\Bigl(-\frac1n\Bigr)+O(1)=(\e^{-1}-2\e^{-2})\,n+O(1).
\]
This proves part (b).

Lemma~\ref{lem:condvar} shows what matters: the number of the quadruples $(x,x',p,q)$ with $x\ne x'$, $p\ne q$, $\sigma_p(x)=\sigma_q(x)$ and $\sigma_p(x')=\sigma_q(x')$. It is close to $n^4$ for a typical square, but it has the order $n^5$ for the table of an abelian group.

\subsection{Configurations in a random square}
From now on $L$ is uniformly random, and $V$ is independent of $L$. We use the following theorem.

\begin{theorem}[Kopfov\'a, Kwan, Montgomery and Petrova {\cite[Theorem~1.1]{KKMP}}]\label{thm:KKMP}
For fixed $h$, the probability that a uniformly random Latin square of order $n$ contains a given partial Latin square with $h$ entries is $(1+o(1))n^{-h}$ as $n\to\infty$.
\end{theorem}

The error is uniform, because the probability depends only on the isotopy class of the partial square, and there are finitely many classes for given $h$.

Let $\Gamma$ be a finite bipartite graph without multiple edges, with the vertex classes $\mathcal V$ and $\mathcal P$. Let every edge $f$ have a label $\ell(f)$ in a finite set $\mathcal X$, such that two edges with a common end in $\mathcal P$ have different labels. A \emph{row assignment} $\varrho=(x,b)$ consists of an injective map $x$ from $\mathcal X$ to the rows of $L$ and of any map $b$ from $\mathcal P$ to the rows. Let $g_\Gamma(\varrho)$ be the number of its \emph{solutions}, that is of the pairs $(a,z)$ of maps from $\mathcal P$ and from $\mathcal V$ to the symbols such that $z$ is injective, the pairs $(a_i,b_i)$, $i\in\mathcal P$, are different, and
\begin{equation}\label{eq:solution}
 \sigma_{a_ib_i}\bigl(x_{\ell(f)}\bigr)=z_u\qquad\text{for every edge }f=(u,i),\ u\in\mathcal V,\ i\in\mathcal P.
\end{equation}
Let $N=|\mathcal X|+|\mathcal P|$, and let $\tau$ be the number of the connected components of $\Gamma$ which are trees; a vertex without edge is a tree. The \emph{rank} of a component is the number of its edges minus the number of its vertices plus one.

\begin{lemma}\label{lem:motifs}
\begin{enumerate}
\item[(a)] $\E\sum_\varrho g_\Gamma(\varrho)=O(n^{N+\tau})$.
\item[(b)] If a component of $\Gamma$ has rank at least $2$, then $\E\sum_\varrho g_\Gamma(\varrho)=O(n^{N+\tau-1})$.
\item[(c)] If every component is a path or a cycle, and if $\mathcal X=\mathcal V$ and the label of each edge is its end in $\mathcal V$, then $\E\sum_\varrho g_\Gamma(\varrho)=(1+o(1))n^{N+\tau}$.
\end{enumerate}
The constants depend only on $\Gamma$.
\end{lemma}
\begin{proof}
\emph{Solutions as maps.} Let $\mathcal S$ be the bipartite graph whose vertices are the columns and the symbols of $L$, and where a column $y$ and the symbol $L(z,y)$ are joined by an edge with the label $z$, for every row $z$. At each vertex of $\mathcal S$ every label occurs exactly once. The equation $\sigma_{ab}(x)=z$ means that there is a column which is joined to $a$ by an edge with the label $x$, and to $z$ by an edge with the label $b$. So let $\Gamma^\sharp$ be the graph obtained from $\Gamma$ by placing a new vertex $y_f$ on every edge $f=(u,i)$, and give the label $x_{\ell(f)}$ to the edge from $y_f$ to $i$ and the label $b_i$ to the edge from $y_f$ to $u$. A solution is a map from $\Gamma^\sharp$ to $\mathcal S$ which preserves edges and labels. On each component it is determined by the image of one vertex. So each component has at most $n$ solutions.

\emph{Different rows.} Let the $N$ rows of $\varrho$ be different. Then the labels at each vertex of $\Gamma^\sharp$ are different, and the solutions are locally injective maps. Such maps are injective on fundamental groups. So the image of a component which contains a cycle contains a cycle, and the image of a component of rank at least $2$ has rank at least $2$, since a free group of rank $2$ is not a subgroup of $\Z$. Let the image of a solution have $V_0$ vertices and $E_0$ edges. A component of the image which is a tree can only come from trees, so $V_0-E_0\le\tau$, and $V_0-E_0\le\tau-1$ in case (b). For given $\varrho$ there are at most $Cn^{V_0}$ such images. Each of them is a set of $E_0$ entries of $L$, which has probability $O(n^{-E_0})$ by Theorem~\ref{thm:KKMP}. So $\E g_\Gamma(\varrho)=O(n^\tau)$, and $O(n^{\tau-1})$ in case (b).

\emph{Coinciding rows.} Now let the rows of $\varrho$ have only $N-c$ different values, where $c\ge1$; there are $O(n^{N-c})$ such assignments. For a component $\kappa$ let $c_\kappa$ be the number of its own rows (those of its labels and of its elements of $\mathcal P$) minus the number of their values. We have $\sum_\kappa c_\kappa\le c$. Indeed, consider the $j$ elements $i\in\mathcal P$ with a given value $b_i$. If this value is also taken by $x$, it contributes $j$ to $c$ and at most $j$ to the sum; otherwise it contributes $j-1$ to $c$ and at most $j-1$ to the sum. So at most $c/2$ components have $c_\kappa\ge2$, and they have at most $n$ solutions each, like the trees. We claim that for each component $\kappa$ which is not a tree and has $c_\kappa\le1$ the image of every solution contains a cycle. Then the mean number of solutions for these components together is $O(1)$, as above, and $\E g_\Gamma(\varrho)=O(n^{\tau+\lfloor c/2\rfloor})$. As $\lfloor c/2\rfloor-c\le-1$, these assignments contribute $O(n^{N+\tau-1})$ to the sum. This proves (a) and (b).

To prove the claim, choose a cycle of $\kappa$. If its rows are different, we are done. Otherwise there is exactly one coincidence among them, either $x_{\ell(f)}=b_i$ or $b_i=b_{i'}$.

Suppose that $x_{\ell(f)}=b_i$. If the two edges at $y_f$ have the same label for an edge $f=(u,i)$ of the cycle, their other ends $i$ and $u$ have the same image. This happens for at most one edge $f$, because the edges at $i$ have different labels. We identify $i$ and $u$. There remains a cycle with an additional edge. At the new vertex the labels are $b_i$, the label of the second edge at $i$ and the label $b_{i'}$ of the second edge at $u$; they are different, since there is only one coincidence. So the map is locally injective on the new graph, and the image contains a cycle.

Suppose that $b_i=b_{i'}$, where $i\ne i'$ have a common neighbour $u$ in the cycle, and let $f=(u,i)$, $f'=(u,i')$. The two edges at $u$ have the same label, so $y_f$ and $y_{f'}$ have the same image. If $\ell(f)=\ell(f')$, then also $a_i=a_{i'}$, which is excluded because the pairs $(a_i,b_i)$ and $(a_{i'},b_{i'})$ are different. So $\ell(f)\ne\ell(f')$. We identify $y_f$ and $y_{f'}$; the labels at the new vertex are different. If the cycle has length $4$ in $\Gamma$, we do this at both elements of $\mathcal V$, and there remains a cycle of length $4$ through $i$ and $i'$ in the new graph. If it is longer, $i$ and $i'$ have only one common neighbour, and a cycle also remains. Again the map is locally injective on the new graph. In all other cases the labels at each vertex are already different.

\emph{Part (c).} By the last step it suffices to consider assignments with different rows, of which there are $n^N(1+O(\frac1n))$. Let $\Gamma$ have $F$ edges. Two edges $f$, $f'$ of $\Gamma$ with a common end have different columns $y_f\ne y_{f'}$: these columns are joined to a common symbol by edges with different labels. Now a row $x_u$ is the label of the edges $(y_f,i)$ with $f\ni u$, and a row $b_i$ is the label of the edges $(y_f,u)$ with $f\ni i$. So the images of the $2F$ edges of $\Gamma^\sharp$ are different. The number of vertices of $\Gamma^\sharp$ is $2F+\tau$, since the components are paths or cycles. An injective map from these vertices to columns and symbols, which respects the two sorts, gives $2F$ triples which form a partial Latin square, and satisfies the conditions on the $z_u$ and on the $(a_i,b_i)$. There are $n^{2F+\tau}(1+O(\frac1n))$ such maps, and by Theorem~\ref{thm:KKMP} each is a solution with probability $(1+o(1))n^{-2F}$. The solutions which are not injective have an image with $2F$ edges and at most $2F+\tau-1$ vertices, so their mean number is $O(n^{\tau-1})$.
\end{proof}

\subsection{Moments}
For a row $x$, a symbol $z$ and a pair $p$ let
\[
 \delta(x,z;p)=\ind_{\sigma_p(x)=z}-\frac1n .
\]
For fixed values of two of the three variables $x$, $z$, $p$ the sum over the third one is zero. Put
\[
 \zeta_s(p)=\sum_{x_1,\dots,x_s}\ \prod_{j=1}^s\delta\bigl(x_j,V(x_j);p\bigr),\qquad Z_s=\sum_p\zeta_s(p),
\]
where the $x_j$ are different rows. Expanding a product of factors $\delta+\frac1n$ we get
\begin{equation}\label{eq:rsexpansion}
 (m_p)_k=\sum_{s=0}^k\binom ks\frac{(n-s)_{k-s}}{n^{k-s}}\,\zeta_s(p),\qquad F_k-\E F_k=\sum_{s=2}^k\binom ks\Bigl(1+O_k\Bigl(\frac1n\Bigr)\Bigr)(Z_s-\E Z_s),
\end{equation}
since $\zeta_0=1$ and $Z_1=0$. For a given target system the mean of $\zeta_s(p)$ depends only on $s$ and $n$, by the first formula and \eqref{eq:factorial}. In particular $\E\zeta_2(p)=\frac1n$.

\begin{proposition}\label{prop:momentsRS}
Let $s_1,\dots,s_r\ge2$ be fixed. For a uniformly random $L$, as $n\to\infty$,
\[
 \E\prod_{i=1}^r\frac{Z_{s_i}}n\ \longrightarrow\ \sum_\pi\ \prod_{\{i,i'\}\in\pi}s_i!\prod_{\{i\}\in\pi}\ind_{s_i=2},
\]
where $\pi$ runs over the partitions of $\{1,\dots,r\}$ into pairs $\{i,i'\}$ with $s_i=s_{i'}$ and sets with one element.
\end{proposition}
\begin{proof}
Expand the product, and group the terms according to the coincidences between rows. For given $L$, since $V$ maps $m$ different rows to $m$ uniformly random different symbols,
\begin{equation}\label{eq:SG}
 \E\Bigl[\prod_iZ_{s_i}\,\Big|\,L\Bigr]=\sum_G\frac{S(G)}{(n)_m},\qquad S(G)=\sum_{(x_c),(z_c)}\ \sum_{p_1,\dots,p_r}\ \prod_{(c,i)}\delta(x_c,z_c;p_i).
\end{equation}
Here $G$ is a bipartite graph without multiple edges between $m$ \emph{cells} $c$ and the \emph{lists} $1,\dots,r$; the list $i$ has degree $s_i$, its edges are numbered from $1$ to $s_i$, and every cell has degree at least $1$. The rows $x_c$ are different, the symbols $z_c$ are different, and the last product is over the edges of $G$. We have to find the limit of $n^{-(m+r)}\E S(G)$.

\emph{Step 1: variables which occur only once.} Suppose that one of the variables $x_c$ or $z_c$ occurs in only one factor. The sum of this factor over all values of the variable is zero. So the sum over the values which are different from those of the other variables of the same sort is minus the sum over these other values; that is, we identify the variable with another one. We repeat this. So $S(G)$ is a linear combination, with coefficients $\pm1$, of a bounded number of similar sums, in which the variables $x_c$ are divided into classes, and also the $z_c$, different classes have different values, and \emph{every class occurs in at least two factors} (with multiplicity). Every identification absorbs a variable of a cell which has degree $1$ in $G$. We fix one of these sums. Let $N_x$ be the number of classes of the variables $x_c$.

\emph{Step 2: a bound.} We also fix the coincidences between $p_1,\dots,p_r$; let $N_p$ be the number of classes of lists. Let $\Gamma$ be the bipartite graph whose vertices are the classes of the variables $z_c$ and the classes of lists, and whose edges are the \emph{different} factors $\delta(x,z;p)$, with the class of $x$ as label. (Here two edges with the same ends and different labels are possible.) If a factor occurs several times, bound all but one of them by $1$. Then use $|\delta(x,z;p)|\le\ind_{\sigma_p(x)=z}+\frac1n$ and expand. Let $\mathcal E$ be the set of the edges for which $\frac1n$ is taken. If two of the other edges have the same ends, or if they have the same end in $\mathcal P$ and the same label, there is no solution, as $\sigma_p$ is a bijection. Otherwise Lemma~\ref{lem:motifs}(a) shows that the mean of the term is $O(n^\theta)$ with
\begin{equation}\label{eq:theta}
 \theta=N_x+N_p+\tau(\Gamma\setminus\mathcal E)-|\mathcal E|\le N_x+N_p+\tau(\Gamma),
\end{equation}
where $\tau(\cdot)$ is the number of trees among the components; removing an edge creates at most one new tree.

Let $t_p=r-N_p$, and let $t_c$ be $m$ minus the number of different pairs (class of $x_c$, class of $z_c$). This is the number of \emph{complete} identifications of cells. We have $m-N_x\ge t_c$, with equality if and only if every class of variables $x_c$ is combined with only one class of variables $z_c$. The numbers $t_c$ and $t_p$ are sums of contributions $t_c(\kappa)$, $t_p(\kappa)$ of the components $\kappa$ of $\Gamma$. \emph{If $\kappa$ is a tree, then $t_c(\kappa)+t_p(\kappa)\ge1$.} Indeed $\kappa$ has a leaf, because every vertex of $\Gamma$ has an edge. If the leaf is a class of variables $z_c$, only one factor $\delta(x,z;p)$ contains it, and it occurs at least twice. So two lists or two cells of the same list are identified. If the leaf is a class of lists, all the cells of a list are identified, and there are at least two of them. Hence $\theta\le m+r$ in all cases.

\emph{Step 3: equality.} The terms with $\theta<m+r$ are negligible. Suppose that $\theta=m+r$. Then $m-N_x=t_c$; $t_c(\kappa)+t_p(\kappa)$ is $1$ if $\kappa$ is a tree, and $0$ if it is not.

Suppose that a component $\kappa$ has rank $\varkappa\ge2$, and let $\mathcal E_\kappa$ be the part of $\mathcal E$ in $\kappa$. If a component of $\kappa\setminus\mathcal E_\kappa$ has rank at least $2$, the term is negligible by Lemma~\ref{lem:motifs}(b). Otherwise $\kappa\setminus\mathcal E_\kappa$ consists of trees, say $\tau_\kappa$, and of components of rank $1$. Counting vertices minus edges we get $\tau_\kappa=1-\varkappa+|\mathcal E_\kappa|$, so that $\tau_\kappa-|\mathcal E_\kappa|\le-1$, and $\theta<m+r$. So the terms with components of rank at least $2$ are negligible.

Next suppose that a class of variables $z_c$ is combined with two different classes of variables $x_c$, in a component $\kappa$ of rank at most $1$. Divide this vertex of $\kappa$ into two, according to one of these classes and the other ones. As each class of variables $x_c$ is combined with only one class of variables $z_c$, all its occurrences are now at one of the two vertices, so there are still at least two factors at each vertex, counted with multiplicity, and the argument with leaves applies to every tree obtained in this way. If $\kappa$ was a tree, we get two trees, and $t_c(\kappa)+t_p(\kappa)\ge2$. If $\kappa$ had rank $1$, we get at least one tree, and $t_c(\kappa)+t_p(\kappa)\ge1$. Both are impossible.

So all identifications of cells are complete. The components of $\Gamma$ are of the following types.

(P) \emph{A tree with $t_p=1$, $t_c=0$.} Two lists $i$, $i'$ are identified. As $t_c=0$, a leaf is not a list, and by the argument above it is a single cell which belongs to $i$ and to $i'$. So all leaves are neighbours of the same vertex, the tree is a star, and the lists $i$ and $i'$ have the same cells and are a component of $G$.

(M) \emph{A tree with $t_c=1$, $t_p=0$.} Two cells $c$, $c'$ are identified, and one of them, say $c$, has degree $1$ in $G$. Let $i$ be the list which contains it. A leaf which is a class of cells must be $\{c,c'\}$, where both cells belong to $i$ and to no other list. A leaf which is a list has only the cells $c$, $c'$, so it is $i$. The tree has at least two leaves, so it is a single edge. The list $i$ has two cells, which are in no other list.

(C) \emph{A component of rank $1$ without identifications.} All its vertices have degree at least $2$, so it is a cycle of length at least $4$ and a component of $G$.

\emph{Step 4: values.} So $\E S(G)=o(n^{m+r})$ unless all components of $G$ are pairs of lists with the same $k\ge2$ cells, lists with two cells of degree $1$, or cycles of length at least $4$. (Two lists with the same two cells are of the first and of the third kind.) In this case choose one of the possible types (P), (M), (C) for each component, and consider the corresponding term. Suppose first that the type (C) does not occur. We have $\sum_{x,z}\delta(x,z;p)^2=n-1$ for every $p$, and the exclusion of a bounded number of values of $x$ or of $z$ changes this sum by $O(1)$. So in the type (P) the sum over the variables of the component is $\sum_p(n+O(1))^k=n^{k+2}(1+O(\frac1n))$, for all values of the other variables. In the type (M) the two identifications give the sign $(-1)^2$, and the sum is $\sum_p(n+O(1))=n^3(1+O(\frac1n))$. Hence the term is $n^{m+r}(1+O(\frac1n))$.

Now suppose that the set $\mathcal C$ of the components of type (C) is not empty. The sums over the variables of the other components have the same values as before, up to a relative error $O(\frac1n)$. By Step~2 for the graph $\mathcal C$, this error is negligible, and it remains to consider the signed sum over the variables in $\mathcal C$. Let $\mathcal C$ have $m_1$ cells, $r_1$ lists and $F$ edges. Expand all the factors $\delta(x,z;p)=\ind_{\sigma_p(x)=z}-\frac1n$. If $\frac1n$ is taken for the set $\mathcal E$ of edges, there remain cycles and $|\mathcal E|$ paths. By Lemma~\ref{lem:motifs}(c) the mean of the term is
\[
 (-1)^{|\mathcal E|}n^{-|\mathcal E|}(1+o(1))\,n^{m_1+r_1+|\mathcal E|}.
\]
The sum over all subsets $\mathcal E$ of the $F$ edges is $o(n^{m_1+r_1})$. So the terms with components of type (C) are negligible.

Therefore $n^{-(m+r)}\E S(G)$ tends to $1$ if all components of $G$ are pairs of lists with the same cells or lists with two cells of degree $1$, and to $0$ otherwise. The first graphs define a partition $\pi$ as in the statement, and each $\pi$ is obtained from $\prod s_i!$ graphs $G$, where the product is over the pairs.
\end{proof}

\subsection{End of the proof}
The number $\sum_{p\ne q}w_{pq}(w_{pq}-1)$ for the targets $\sigma_p$ counts the solutions \eqref{eq:solution} for a cycle of length $4$ with $|\mathcal V|=|\mathcal X|=|\mathcal P|=2$. So by Lemma~\ref{lem:motifs}(a) its mean is $O(n^4)$. For given $L$ the mean of $F_k$ is $n^2$ if $k\le n$, and $0$ otherwise. So Proposition~\ref{prop:tails}, applied for each $L$, gives
\[
 \norm{F_k-\E F_k}_2\le C^k\sqrt{k!}\;n\qquad\text{for all }n,k\ge1 .
\]
By Proposition~\ref{prop:momentsRS} the variables $\frac1n(Z_s-\E Z_s)$, $s\ge2$, converge jointly in law, with their moments, to independent centred Gaussian variables of variance $s!$, and by \eqref{eq:rsexpansion} the variables $\frac1n(F_k-\E F_k)$ converge to $\sum_{s=2}^k\binom ks\Gau_s$. This is the situation of Section~\ref{sec:proofs} with $\omega=0$. The proof given there shows that $\frac1n(N_0-\E N_0)$ converges in law, with its variance, to a centred Gaussian variable of variance $\e^{-1}-2\e^{-2}$. This proves part (c) of Theorem~\ref{thm:rowsymbol}.\qed

%% file: sections/10-numerics.tex
\section{Numerical data}\label{sec:numerics}

\programsplace\ They are not part of the proofs. The first one simulates $R$, with $100\,000$ pairs of random permutations for each pair of squares. Table~\ref{tab:data} gives the simulated variance, where the exact mean was used, and the value predicted by Theorem~\ref{thm:main} without the error term. The random squares were produced with the Markov chain of Jacobson and Matthews \cite{JM}, by $n^3$ steps from the cyclic square; the mixing time of this chain is not known. Each line ``random, random'' is based on one pair of such squares, and the second one is used again in the last block.

\begin{table}[ht]
\centering
\begin{tabular}{l r c c c c}
\toprule
squares & $n$ & $\rho_J$ & $\rho_K$ & $\Var R/n^2$, simulated & limit formula\\
\midrule
$\Z_n$, $\Z_n$ & $15$ & $0.000$ & $0.000$ & $0.1079$ & $0.0972$\\
 & $31$ & $0.000$ & $0.000$ & $0.1019$ & $0.0972$\\
 & $63$ & $0.000$ & $0.000$ & $0.0994$ & $0.0972$\\
 & $127$ & $0.000$ & $0.000$ & $0.0988$ & $0.0972$\\
\addlinespace
$\F_2^d$, $\F_2^d$ & $16$ & $0.938$ & $0.938$ & $0.1886$ & $0.1567$\\
 & $32$ & $0.969$ & $0.969$ & $0.1737$ & $0.1607$\\
 & $64$ & $0.984$ & $0.984$ & $0.1692$ & $0.1628$\\
 & $128$ & $0.992$ & $0.992$ & $0.1671$ & $0.1638$\\
\addlinespace
$\F_2^d$, $\Z_n$ & $16$ & $0.938$ & $0.062$ & $0.1078$ & $0.1012$\\
 & $32$ & $0.969$ & $0.031$ & $0.1024$ & $0.0993$\\
 & $64$ & $0.984$ & $0.016$ & $0.0996$ & $0.0982$\\
 & $128$ & $0.992$ & $0.008$ & $0.0974$ & $0.0977$\\
\addlinespace
random, random & $16$ & $0.062$ & $0.063$ & $0.1083$ & $0.0975$\\
 & $32$ & $0.031$ & $0.031$ & $0.1019$ & $0.0973$\\
 & $64$ & $0.015$ & $0.016$ & $0.0994$ & $0.0972$\\
\addlinespace
$\F_2^d$, random & $16$ & $0.938$ & $0.063$ & $0.1076$ & $0.1012$\\
 & $32$ & $0.969$ & $0.031$ & $0.1023$ & $0.0992$\\
 & $64$ & $0.984$ & $0.016$ & $0.0997$ & $0.0982$\\
\bottomrule
\end{tabular}
\medskip
\caption{Simulated variances; the standard errors are at most $0.0009$. The formula is $\e^{-1}-2\e^{-2}+\frac1{2\e^2}\rho_J\rho_K$.}\label{tab:data}
\end{table}

The differences decrease with $n$, roughly like $1/n$, and the contribution of the intercalates is clearly visible for two copies of the table of $\F_2^d$. The second program works in exact arithmetic. It checks the means \eqref{eq:factorial} by enumeration for orders $3$ and $4$, the expansion in the proof of Lemma~\ref{lem:expansion} for $k=2,3$, order $4$ and a few permutations, the values in Lemma~\ref{lem:values} for four squares of orders $4$ and $5$, where $k=2,3$ in part (a), and Lemma~\ref{lem:special} for all configurations with two, three or four lists of lengths two, three or four, and at most eight positions: up to the names of the rows and columns of the first list these are $22\,396$ connected configurations with degrees at least $2$, and the special ones are the only ones in which no exploration has two single steps.

Table~\ref{tab:conj} concerns the conjugates. For each square $L$ we took $20\,000$ random relabellings, and simulated the four numbers $r(L',L'')$. The variances for the transpose and for a cyclic permutation of the coordinates are close to the limits for all squares. For the exchange of rows and symbols they have the order $n^3$ for the tables of $\Z_n$ and $\F_2^d$, as in Theorem~\ref{thm:rowsymbol}(b).

\begin{table}[ht]
\centering
\begin{tabular}{l r c c c c c}
\toprule
 & & \multicolumn{2}{c}{transpose} & rows, symbols & columns, symbols & cyclic\\
\cmidrule(lr){3-4}
$L$ & $n$ & shift & variance & variance & variance & variance\\
\midrule
$\Z_n$ & $31$ & $-0.237$ & $0.223$ & $3.12$ & $3.06$ & $0.101$\\
 & $63$ & $-0.229$ & $0.207$ & $6.13$ & $6.14$ & $0.101$\\
 & $127$ & $-0.227$ & $0.200$ & $12.49$ & $12.61$ & $0.098$\\
\addlinespace
$\F_2^d$ & $32$ & $-0.231$ & $0.384$ & $3.22$ & $3.23$ & $0.173$\\
 & $64$ & $-0.227$ & $0.355$ & $6.19$ & $6.39$ & $0.167$\\
 & $128$ & $-0.232$ & $0.341$ & $12.41$ & $12.37$ & $0.167$\\
\addlinespace
random & $30$ & $-0.236$ & $0.202$ & $0.106$ & $0.109$ & $0.103$\\
 & $60$ & $-0.227$ & $0.196$ & $0.104$ & $0.101$ & $0.099$\\
\midrule
limit, $\rho_L\to0$ & & $-0.223$ & $0.194$ & $0.097$ & $0.097$ & $0.097$\\
limit, $\rho_L\to1$ & & $-0.223$ & $0.330$ & & & $0.165$\\
\bottomrule
\end{tabular}
\medskip
\caption{Conjugates. The shift is $(\text{mean}-(1-\e^{-1})n^2)/n$, with standard error at most $0.005$. The variances are divided by $n^2$, with relative standard error about $0.01$. The random squares were produced as for Table~\ref{tab:data}; of the two squares which we tried for each of the orders $30$ and $60$, the table contains the first one, and the results for the second one are similar. The limits in the two columns for the symbols are those for random squares.}\label{tab:conj}
\end{table}

Further programs work with exact numbers. For the transpose they compute $\E(m_{ab})_k$ and $\E N_0$ by enumeration of all permutations $\Theta$, for several squares of orders $5$ to $9$. In these examples $n^2(\E(m_{ab})_k-1+\frac kn)$, averaged over $a\ne b$, is between $-1.3$ and $36$ for $k\le4$, and $\E N_0-\e^{-1}n^2-\e^{-3/2}n$ is between $0.4$ and $1.5$; compare Lemma~\ref{lem:poisson}. They also give the mean of $r(L,L^{\mathsf T})$ over all Latin squares of order $5$, quoted in Section~\ref{ss:bereg}. Table~\ref{tab:bereg} compares some values of \cite[Table~3]{Bereg} with the two main terms for $\E(n^2-r(L,L^{\mathsf T}))$ in Corollary~\ref{cor:conj}. Finally, for the exchange of rows and symbols, $n^{-4}\sum_{p\ne q}w_{pq}(w_{pq}-1)$ is $58.0$ for the table of $\Z_{60}$, and $1.03$ and $1.04$ for two random squares of order $60$.

\begin{table}[ht]
\centering
\begin{tabular}{l c c c c c c}
\toprule
$n$ & $5$ & $8$ & $10$ & $13$ & $16$ & $20$\\
\midrule
\cite[Table~3]{Bereg} & $11.28$ & $25.97$ & $39.55$ & $65.55$ & $98.44$ & $152.06$\\
$\e^{-1}n^2+\e^{-3/2}n$ & $10.31$ & $25.33$ & $39.02$ & $65.07$ & $97.75$ & $151.61$\\
\bottomrule
\end{tabular}
\medskip
\caption{The column $r(A,A^T)$ of \cite[Table~3]{Bereg} and the two main terms of the mean number of missing pairs.}\label{tab:bereg}
\end{table}

%% file: sections/declaration.tex
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The results on two squares (Theorems~\ref{thm:main} and~\ref{thm:joint}) and their first proofs were found by \originaltool. They were then checked, simplified in several places and rewritten with Claude Opus~5.6 (Anthropic), used through Claude Code. The proof of the variance in Section~\ref{sec:variance}, with its error term, and the results on conjugates (Theorems~\ref{thm:conj} and~\ref{thm:rowsymbol}) with their proofs were found with Claude Opus~5.6, which was also used for the text, the programs and the bibliography. The formal proof was written and audited by separate AI agents (Claude Opus~5.6 and Sonnet~5.6); the audit compared the formal statements with this text. The author directed the work. The proofs have been reread critically by separate AI agents. These rereadings are not a substitute for peer review: no human expert has checked the paper.

%% file: main.bbl
\begin{thebibliography}{KKMP26}

\bibitem[Ber24]{Bereg}
Sergey Bereg.
\newblock Computing random $r$-orthogonal {Latin} squares, 2024.
\newblock Version 3; also in the proceedings of COCOA 2023, Lecture Notes in
  Comput. Sci. 14462.
\newblock \href {https://arxiv.org/abs/2311.00992} {\path{arXiv:2311.00992}}.

\bibitem[Bol84]{Bol}
Erwin Bolthausen.
\newblock An estimate of the remainder in a combinatorial central limit
  theorem.
\newblock {\em Z. Wahrsch. Verw. Gebiete}, 66:379--386, 1984.
\newblock \href {https://doi.org/10.1007/BF00533704}
  {\path{doi:10.1007/BF00533704}}.

\bibitem[Dav26]{Dav}
Eli Davarashvili.
\newblock A 193-self-orthogonal {Latin} square of order 14 and the spectrum of
  $r$-self-orthogonal {Latin} squares, 2026.
\newblock Preprint, 14 December 2026.
\newblock \href {https://doi.org/10.5281/zenodo.25183478}
  {\path{doi:10.5281/zenodo.25183478}}.

\bibitem[Hoe51]{Hoe}
Wassily Hoeffding.
\newblock A combinatorial central limit theorem.
\newblock {\em Ann. Math. Statistics}, 22:558--566, 1951.
\newblock \href {https://doi.org/10.1214/aoms/1177729545}
  {\path{doi:10.1214/aoms/1177729545}}.

\bibitem[JM96]{JM}
Mark~T. Jacobson and Peter Matthews.
\newblock Generating uniformly distributed random {Latin} squares.
\newblock {\em J. Combin. Des.}, 4(6):405--437, 1996.

\bibitem[KKMP26]{KKMP}
Lenka Kopfov{\'a}, Matthew Kwan, Richard Montgomery, and Kalina Petrova.
\newblock Asymptotic probabilities in random {Latin} squares, 2026.
\newblock Version 2, 19 November 2026.
\newblock \href {https://arxiv.org/abs/2611.24564} {\path{arXiv:2611.24564}}.

\bibitem[KS18]{KS}
Matthew Kwan and Benny Sudakov.
\newblock Intercalates and discrepancy in random {Latin} squares.
\newblock {\em Random Structures Algorithms}, 52(2):181--196, 2018.
\newblock We cite the numbering of the preprint.
\newblock \href {https://arxiv.org/abs/1607.04981} {\path{arXiv:1607.04981}},
  \href {https://doi.org/10.1002/rsa.20742} {\path{doi:10.1002/rsa.20742}}.

\bibitem[KSS22]{KSS}
Matthew Kwan, Ashwin Sah, and Mehtaab Sawhney.
\newblock Large deviations in random {Latin} squares.
\newblock {\em Bull. Lond. Math. Soc.}, 54(4):1420--1438, 2022.
\newblock \href {https://arxiv.org/abs/2106.11932} {\path{arXiv:2106.11932}}.

\bibitem[Vin26]{Int}
Emma Vine.
\newblock A central limit theorem for intercalates in random {Latin} squares,
  2026.
\newblock Preprint, not peer reviewed; \intercalatesdoi.

\bibitem[XC06]{XC}
Yunqing Xu and Yanxun Chang.
\newblock Existence of $r$-self-orthogonal {Latin} squares.
\newblock {\em Discrete Math.}, 306:124--146, 2006.
\newblock \href {https://doi.org/10.1016/j.disc.2005.11.012}
  {\path{doi:10.1016/j.disc.2005.11.012}}.

\bibitem[XL14]{XL}
YunQing Xu and LianTao Lan.
\newblock Existence of $(3,2,1)$-conjugate $r$-orthogonal {Latin} squares.
\newblock {\em Sci. Sin. Math.}, 44(2):193--210, 2014.
\newblock \href {https://doi.org/10.1360/012013-199}
  {\path{doi:10.1360/012013-199}}.

\bibitem[ZBCL97]{ZBCL}
Lincheng Zhao, Zhidong Bai, Chern-Ching Chao, and Wen-Qi Liang.
\newblock Error bound in a central limit theorem of double-indexed permutation
  statistics.
\newblock {\em Ann. Statist.}, 25:2210--2227, 1997.
\newblock \href {https://doi.org/10.1214/aos/1069362395}
  {\path{doi:10.1214/aos/1069362395}}.

\bibitem[Zha13]{Zh}
Hantao Zhang.
\newblock 25 new $r$-self-orthogonal {Latin} squares.
\newblock {\em Discrete Math.}, 313(17):1746--1753, 2013.
\newblock \href {https://doi.org/10.1016/j.disc.2013.04.021}
  {\path{doi:10.1016/j.disc.2013.04.021}}.

\bibitem[ZZ03]{ZZ}
Lie Zhu and Hantao Zhang.
\newblock Completing the spectrum of $r$-orthogonal {Latin} squares.
\newblock {\em Discrete Math.}, 268:343--349, 2003.
\newblock \href {https://doi.org/10.1016/S0012-365X(03)00053-0}
  {\path{doi:10.1016/S0012-365X(03)00053-0}}.

\end{thebibliography}
